\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{microtype,enumitem,booktabs}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Integral cores, small generators, and finite braid group images},
  pdfauthor={Zhenyu Sun},
  pdfsubject={Braided fusion categories and property F (MSC 2020 18M20, 18M15, 20F36)},
  pdfkeywords={braided fusion categories, Frobenius-Perron dimension,
    weak group-theoreticity, de-equivariantization, quadratic Gauss sums, property F}
}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
\fi
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\newcommand{\one}{\mathbf 1}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Vect}{\operatorname{Vec}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\id}{\operatorname{id}}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.4em,itemsep=3pt}
\allowdisplaybreaks[1]

\title{Integral cores, small generators,\\and finite braid group images}
\author{Zhenyu Sun}
\date{December 13, 2026}

\begin{document}
\maketitle

\begin{abstract}
Every weakly integral braided fusion category over \(\CC\) generated
by simple objects of Frobenius--Perron dimension less than seven
has finite braid group images (property~F). More generally, let
\(X\) be simple in a complex braided fusion category and put \(M=\FPdim(X)^2\). We prove that
\(X\) generates a weakly group-theoretical subcategory if \(M\) is
an integer less than \(49\), if \(M=2^a p\) for an odd prime \(p\)
and \(a\in\{0,1,2,3\}\), or if \(M\) is square-free with at most
three odd prime factors. The integral core of the adjoint subcategory
restricts the dimensions of the summands of \(XX^*\). We use these restrictions
to bound the contribution of small
summands to the ribbon trace on \(X^2\), then compare this bound
with estimates from quadratic Gauss sums. In dimension
six we also use braid representations on three and four strands.
For arbitrary square-free \(M\), weak group-theoreticity of the
generated category implies solvability. Under this hypothesis we
describe its adjoint subcategory and determine the weighted
spectrum and projective order of the normalized self-braiding.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

We work over \(\CC\). Let \(\C\) be a braided fusion category. For an object
\(V\) of \(\C\), the braiding of adjacent factors defines a homomorphism
\(B_n\to\Aut_{\C}(V^{\otimes n})\). The category has \emph{property~F}
if all these homomorphisms have finite image, for every \(V\) and
every \(n\ge2\). Naidu and Rowell conjectured that property~F is
equivalent to weak integrality, the condition that \(\FPdim(\C)\)
be an integer~\cite[Conjecture~2.3]{NR}.

By Green and Nikshych~\cite[Theorem~7.2]{GN}, every weakly
group-theoretical braided fusion category has property~F.
We ask when the dimension \(d_X=\FPdim(X)\) of a simple object
forces the fusion subcategory \(\gen X\) it generates to be weakly
group-theoretical. The natural parameter is \(d_X^2\), the dimension of
the internal endomorphism algebra \(XX^*\). We give a sufficient
condition covering every integer \(d_X^2<49\) and three infinite
families. Passing from a single generator to a generating set then
gives a criterion for property~F.

\subsection{Main results}
Let \(\mathcal M\) be the following set, with \(a,\delta\in\ZZ\).
\begin{equation}\label{eq:range}
\begin{split}
 \mathcal M={}&\{1,\ldots,48\}\\
 &{}\cup\{2^a p:0\le a\le3,\ p\text{ an odd prime}\}\\
 &{}\cup\{2^\delta pq:0\le\delta\le1,\ p<q\text{ odd primes}\}\\
 &{}\cup\{2^\delta pqr:0\le\delta\le1,\ p<q<r\text{ odd primes}\}.
\end{split}
\end{equation}

\begin{theorem}\label{thm:main}
Let \(X\) be simple in a complex braided fusion category.
If \(d_X^2\in\mathcal M\), then \(\gen X\) is weakly
group-theoretical. If \(d_X^2\) is also square-free, then
\(\gen X\) is solvable.
\end{theorem}

\begin{corollary}\label{cor:global}
A braided fusion category generated by simple objects with squared
dimensions in \(\mathcal M\) is weakly group-theoretical and has
property~F. It is solvable if all the indicated squared dimensions
are square-free. In particular, every weakly integral braided
fusion category generated by simples of dimension strictly less
than seven has property~F.
\end{corollary}

These bounds apply only to the chosen generators. The ambient
category in Theorem~\ref{thm:main} need not be weakly integral.
In Corollary~\ref{cor:global} there is no bound on the rank, the
total dimension, or the dimensions of other simple objects.
For instance, a braided fusion category generated by simple
objects of dimensions \(6\) and \(\sqrt{105}\) has property~F,
since \(105=3\cdot5\cdot7\). For comparison, Natale and Plavnik
proved solvability for weakly
integral braided fusion categories in which \emph{every} simple
object has dimension at most two~\cite[Theorem~1.1]{NP}.

The square-free case admits a more precise description. Let
\(n=d_X^2\) be square-free and suppose \(\E=\gen X\) is weakly
group-theoretical. This hypothesis is automatic by
Theorem~\ref{thm:main} when \(n\) has at most three odd prime
factors. For any number of odd prime factors,
Theorem~\ref{thm:squarefree-structure} identifies the adjoint
subcategory of \(\E\) as the equivariantization of a pointed braided category
on the cyclic group of order \(n\). The acting group changes signs
on the odd prime components and contains simultaneous inversion.
This implies solvability of \(\E\). Writing \(n=2^\delta m\)
with \(m\) odd, Theorem~\ref{thm:squarefree-spectrum} gives a
quadratic Gauss sum formula for the spectrum of \(\theta_X^{-1}c_{X,X}\)
and shows that \(c_{X,X}\) has projective order \(4^\delta m\).

\subsection{Outline of the proof}
Suppose \(M=d_X^2\) is an integer. The category \(\E\) is then
weakly integral, and its adjoint subcategory
\(\D=\gen{XX^*}\) is integral. These facts allow us to work
inside \(\E\) with its canonical positive ribbon structure.
The proof compares two decompositions of total dimension \(M\).
The summands of \(XX^*\) generate \(\D\),
while those of \(X^2\) carry the eigenvalues of the self-braiding.

Assume that \(\E\) is not weakly group-theoretical.
De-equivariantizing by a maximal Tannakian subcategory of \(\D\)
gives the obstruction of Theorem~\ref{lem:descent},
\[
 M=k^2\ell(1+n_1+\cdots+n_j),\qquad j\ge1.
\]
Here \(k\) counts the simple summands of the image of \(X\)
with multiplicity, and \(\ell\) is the order of the stabilizer
of one such summand under the invertibles of the core. Lifting the summand to a cyclic equivariantization serves two
purposes. It gives a smaller counterexample of squared dimension
\(M/k^2\) if \(k>1\), and it shows that the stabilizer acts freely
on the noninvertible constituents of the summand's internal
endomorphism algebra. Each \(n_i\) is the dimension of an orbit
representative and has at least two distinct prime divisors by a
character argument.

For \(k=1\), the part of \(XX^*\) in the largest weakly
group-theoretical subcategory of \(\E\) has dimension \(\ell\).
By Theorem~\ref{thm:complement}, the corresponding part of
\(X^2\) has dimension zero or \(\ell\). This puts an upper bound
on the total weight of small summands in the trace equation
\[
 \sum_j w_j\lambda_j=\sqrt M,\qquad \sum_j w_j=M,
\]
where \(w_j\) are the dimensions of the simple summands of \(X^2\)
and \(\lambda_j\) are the corresponding eigenvalues of
\(\theta_X^{-1}c_{X,X}\). In the prime families of
Sections~\ref{sec:prime}--\ref{sec:four-eight}, a lower bound on
the number of terms forces more weight onto the small summands
than the obstruction permits. For three odd primes,
Sections~\ref{sec:triple-large} and~\ref{sec:triple-three} use
mixed differences of arrays of quadratic characters to bound the
weight directly.

For \(d_X=6\), the trace and character restrictions still allow
two spectra with weights \(6,10,10,10\) when \(X^2\) has no
invertible summand. In Section~\ref{sec:six} we exclude the cubic
spectrum by restricting a representation of a finite quotient of
\(B_4\) to three strands. The joint eigenspace of two disjoint
crossings would have weighted dimension \(100\), whereas the
restriction gives an upper bound of \(90\). For the other spectrum,
traces on the composition factors of the three-strand representation
and a rank estimate force two adjacent projections to commute.
Their commutation gives a subalgebra of \(XX^*\) whose dimension
forces the original projection to be scalar.

Excluding dimension six for noninvertible simples in the core
then reduces the number of possible decompositions of \(XX^*\) for
\(M=45,48\) (Sections~\ref{sec:45} and~\ref{sec:fortyeight}).
Section~\ref{sec:consequences} assembles the cases and combines
Corollary~\ref{cor:global} with the converse theorem of Li and
Ruan~\cite{LR} under its positivity hypothesis.

\section{General reductions}\label{sec:reductions}

\subsection{Conventions and weak group-theoreticity}

For a fusion category \(\C\), write \(\Irr(\C)\) for the set of
isomorphism classes of simple objects, \(\C_{\pt}\) for the fusion
subcategory generated by the invertibles, and \(\C_{\ad}\) for the
one generated by \(VV^*\) as \(V\) runs through \(\Irr(\C)\).
We write \(\gen X\) for the full fusion subcategory generated by
\(X\), closed under duals and direct summands.
We suppress associativity constraints, write \(UV=U\otimes V\),
and often express direct-sum decompositions in the Grothendieck ring.
We use the bilinear pairing on this ring given by
\[
  \pair UV=\dim_{\CC}\Hom_{\C}(U,V).
\]

A fusion category is \emph{integral} if all its simple objects have integer
Frobenius--Perron dimension. It is \emph{weakly integral} if
\[
  \FPdim(\C)=\sum_{V\in\Irr(\C)}d_V^2
\]
is an integer. We use the universal faithful grading
\[
  \C=\bigoplus_{g\in U(\C)}\C_g,\qquad \C_e=\C_{\ad}.
\]
Its homogeneous components have equal Frobenius--Perron dimensions.
For the universal grading and the grading by square classes in the
weakly integral case, see~\cite[Sections~3.5 and~4.14]{EGNO}
and~\cite[Propositions~2.3, 2.18 and~2.21]{DGNO}.

A fusion category is \emph{nilpotent} if repeated passage to its adjoint
subcategory eventually gives \(\Vect\). It is
\emph{weakly group-theoretical} if it is categorically
Morita equivalent to a nilpotent fusion category. In particular, every
pointed fusion category is weakly group-theoretical. A tensor functor
is \emph{dominant} if every simple object of the target is a summand
of the image of some object. Weak group-theoreticity is preserved
under extensions and equivariantizations by finite groups, passage to
fusion subcategories, Deligne tensor products, and dominant tensor
images~\cite[Proposition~4.1]{ENO}.

A fusion category is \emph{solvable} if it is Morita equivalent to a
category built from \(\Vect\) by successive cyclic extensions.
Equivalently, one can obtain it from \(\Vect\) by extensions and
equivariantizations by cyclic groups of prime order~\cite[Proposition~4.4]{ENO}.

\subsection{Integer summands and the adjoint subcategory}

\begin{lemma}[Integer summands]\label{lem:integer}
Let \(V\) be an object of a fusion category. If \(d_V\in\ZZ\), then every
direct summand of \(V\) has integer Frobenius--Perron dimension.
\end{lemma}

\begin{proof}
Following~\cite[Lemma~3.5.6]{EGNO}, write \(V=\bigoplus_{j=1}^sV_j\),
listing its simple constituents with multiplicity. For each automorphism
\(\sigma\) of a normal number field containing their dimensions,
\[
  |\sigma(d_{V_j})|\le d_{V_j}.
\]
Indeed, a conjugate of the Perron eigenvalue of the nonnegative integral
fusion matrix of \(V_j\) is another eigenvalue of that matrix.
If \(\sum_jd_{V_j}=N\in\ZZ\), then
\[
  N=\sum_j\operatorname{Re}\sigma(d_{V_j})
  \le\sum_j|\sigma(d_{V_j})|
  \le\sum_jd_{V_j}=N.
\]
Equality throughout forces \(\sigma(d_{V_j})=d_{V_j}\) for all \(j\).
Each \(d_{V_j}\) is therefore a rational algebraic integer, hence an
integer.
\end{proof}

\begin{lemma}[Adjoint generation]\label{lem:adjoint}
Let \(X\) be a simple object of a braided fusion category, and put
\(\E=\gen X\). Then
\begin{equation}\label{eq:adjoint}
  \E_{\ad}=\gen{XX^*}.
\end{equation}
If \(d_X^2\in\ZZ\), then \(\E_{\ad}\) is integral and \(\E\) is weakly
integral.
\end{lemma}

\begin{proof}
The inclusion \(\gen{XX^*}\subseteq\E_{\ad}\) follows from the definition.
For the converse, let \(V\in\Irr(\E)\). The object \(V\) is a summand of a
tensor word \(W\) in \(X\) and \(X^*\). Thus \(VV^*\) is a summand of
\(WW^*\). The braiding reorders its factors, and the Drinfeld isomorphism
identifies \(X^{**}\) with \(X\) as an object. Consequently
\[
  WW^*\cong(XX^*)^{\otimes n}
\]
where \(n\) is the length of \(W\). This proves~\eqref{eq:adjoint}.

If \(d_X^2=M\in\ZZ\), then \((XX^*)^{\otimes n}\) has dimension
\(M^n\). Since \(XX^*\) is self-dual, every simple of \(\E_{\ad}\)
occurs in one of these powers. Lemma~\ref{lem:integer} thus gives
integrality of \(\E_{\ad}\). The universal grading gives
\begin{equation}\label{eq:universal-dimension}
  \FPdim(\E)=|U(\E)|\,\FPdim(\E_{\ad})\in\ZZ.
\end{equation}
\end{proof}

\begin{remark}\label{rem:positive}
A weakly integral fusion category is pseudounitary and has a canonical
positive spherical structure~\cite[Proposition~2.18 and Corollary 2.24]{DGNO}.
In a braided category this supplies a ribbon structure with categorical
dimensions equal to Frobenius--Perron dimensions. We always use this
structure after applying Lemma~\ref{lem:adjoint}. Thus the ambient category
need not come equipped with a pivotal structure.
\end{remark}

\subsection{Joins and cyclic extensions}

\begin{lemma}[Finite joins]\label{lem:join}
Let \(\A\) and \(\B\) be weakly group-theoretical fusion subcategories of a
braided fusion category. Their join \(\A\vee\B\) is weakly
group-theoretical.
\end{lemma}

\begin{proof}
Multiplication defines a tensor functor
\[
  \A\boxtimes\B\longrightarrow\A\vee\B,\qquad
  A\boxtimes B\longmapsto A\otimes B.
\]
The tensorator on \(A\boxtimes B\) and \(A'\boxtimes B'\) interchanges
the two middle factors by \(c_{B,A'}\). The hexagon identities give
coherence. The braiding also reorders every word in the two
subcategories into a product \(A\otimes B\). The functor is therefore
dominant, and the assertion follows by closure under Deligne products
and dominant tensor images.
\end{proof}

\begin{lemma}[Solvable joins and cyclic extensions]
\label{lem:solvable-braided-joins}
In a braided fusion category every finite join of solvable fusion
subcategories is solvable. If a fusion category \(\E\) is
generated by a simple object \(X\) and \(\E_{\ad}\) is solvable, then
\(\E\) is solvable.
\end{lemma}

\begin{proof}
Solvable fusion categories are closed under Deligne products and
dominant tensor images~\cite[Proposition~4.5(i)]{ENO}. Applying
the multiplication functor of Lemma~\ref{lem:join} successively
proves the first assertion.

For the second, let \(g\) be the degree of \(X\) in \(U(\E)\).
Every simple in \(\E\) occurs in a word in \(X\) and \(X^*\), so
its degree lies in \(\gen g\). Faithfulness gives \(U(\E)=\gen g\).
Thus \(\E\) is a cyclic extension of \(\E_{\ad}\), and solvability
follows from~\cite[Proposition~4.5(i)]{ENO}. When \(X\cong X^*\)
we have \(g=g^{-1}\), so \(|U(\E)|\le2\).
\end{proof}

\subsection{Invertible stabilizers and centralizers}

For a simple object \(V\), let
\[
  G[V]=\{g\in\Irr(\C_{\pt}):gV\cong V\}.
\]
This is the stabilizer of \(V\) under tensoring by invertibles.
For each invertible \(g\), Frobenius reciprocity gives
\(\pair g{VV^*}=\pair{gV}V\). Hence
\begin{equation}\label{eq:stabilizer-decomposition}
  VV^*=\bigoplus_{g\in G[V]}g \ \oplus\ W,
\end{equation}
where \(W\) has no invertible constituent. We will use the divisibility
\begin{equation}\label{eq:stabilizer-divides}
  |G[V]|\mid d_V^2
\end{equation}
of~\cite[Lemma~2.2(i)]{DNV}. In general \(d_V^2/|G[V]|\) is an
algebraic integer. When \(d_V^2\in\ZZ\), this is ordinary divisibility
in \(\ZZ\).

\begin{lemma}\label{lem:invertible-square}
Let \(X\) be simple and \(a\) invertible in a braided fusion category.
The multiplicity of \(a\) in
\(X^2\) is at most one. If \(a\) occurs, then
\begin{equation}\label{eq:twist-square}
  aX^*\cong X,\qquad XX^*\cong a^{-1}X^2.
\end{equation}
If \(X^2\) contains two different invertible constituents, then
\(G[X]\ne\{\one\}\).
\end{lemma}

\begin{proof}
Rigidity yields
\[
  \Hom(a,X^2)\cong\Hom(aX^*,X).
\]
The two objects on the right are simple, so this space has dimension
zero or one. In the latter case \(aX^*\cong X\), and tensoring by
\(X\) gives the second isomorphism in~\eqref{eq:twist-square}.
If \(b\ne a\) is another invertible constituent, then \(a^{-1}b\)
occurs in \(XX^*\). By~\eqref{eq:stabilizer-decomposition} it is a
nontrivial member of \(G[X]\).
\end{proof}

For a fusion subcategory \(\A\) of a braided fusion category \(\C\),
its centralizer \(\A'\) consists of the objects whose double braiding
with every object of \(\A\) is the identity. We call this double
braiding the \emph{monodromy}. Two simples \emph{projectively centralize}
one another if their monodromy is scalar. The M\"uger center of \(\C\)
is \(\mathcal Z_2(\C)=\C'\). A fusion category with symmetric braiding
is equivalent to \(\Rep(G,z)\) for a finite group \(G\) and a
central element \(z\) with \(z^2=1\), by Deligne's theorem~\cite[Theorem~2.43]{DGNO}. Forgetting the symmetry gives the
tensor category \(\Rep(G)\). It is therefore weakly
group-theoretical, since \(\Rep(G)\) is Morita equivalent to the
pointed category of \(G\)-graded vector spaces.

\begin{lemma}\label{lem:pointed-centralizes}
In every braided fusion category,
\begin{equation}\label{eq:pointed-centralizes}
  \C_{\pt}\subseteq(\C_{\ad})'.
\end{equation}
Consequently, the pointed subcategory generated by \(G[V]\), for any
simple \(V\), is symmetric.
\end{lemma}

\begin{proof}
If \(g\) is invertible and \(V\) is simple, then \(gV\) is simple.
Their double braiding is therefore scalar, so \(g\) projectively
centralizes \(V\). It follows that \(g\) centralizes \(VV^*\)~\cite[Proposition~3.22]{DGNO}. This proves~\eqref{eq:pointed-centralizes}. Every \(g\in G[V]\) also occurs in
\(VV^*\), so the subcategory generated by \(G[V]\) lies in both
\(\C_{\pt}\) and \(\C_{\ad}\), and is symmetric.
\end{proof}

\subsection{Characters and braid traces}

In a weakly integral braided fusion category with its positive ribbon
structure, let \(S_{UV}=\Tr(c_{V,U}c_{U,V})\) denote the entries of
the unnormalized \(S\)-matrix. For each simple \(U\), the map
\[
 \chi_U(V)=\frac{S_{UV}}{d_U}
\]
is a character of the Grothendieck ring with algebraic integer values~\cite[Propositions~8.13.10 and~8.13.11]{EGNO}. This requires no
nondegeneracy assumption. We also have
\[
 \chi_U(V^*)=\overline{\chi_U(V)}.
\]
Indeed, the fusion matrices commute and \(N_{V^*}=N_V^{\mathsf T}\).
They are therefore simultaneously unitarily diagonalizable. Every
character occurs in the regular representation, so the adjoint
operation acts on its values by complex conjugation.

\begin{lemma}\label{lem:spectral}
Let \(X\) be a simple object of a braided fusion category and suppose
\(M=d_X^2\in\ZZ\). In the canonical positive ribbon structure on
\(\E=\gen X\), let \(a_1,\ldots,a_r\) be the distinct eigenvalues
of \(c_{X,X}\). The corresponding spectral subobjects have positive integral
Frobenius--Perron dimensions \(u_1,\ldots,u_r\) satisfying
\begin{equation}\label{eq:spectral-trace}
  \sum_{j=1}^r u_j=M,\qquad
  \sum_{j=1}^r u_ja_j=\theta_X\sqrt M.
\end{equation}
All \(a_j\) and \(\theta_X\) are roots of unity.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:adjoint} and Remark~\ref{rem:positive} provide the
specified ribbon structure. The twist of every simple object is a
root of unity~\cite[Proposition~6.7(ii)]{DGNO}.
The balancing identity gives
\[
  c_{X,X}^2=\theta_{X^2}(\theta_X^{-1}\otimes\theta_X^{-1}).
\]
Thus a positive power of \(c_{X,X}^2\) is the identity. The
self-braiding has finite order and is diagonalizable.

Let \(V_j\) be the image of the spectral idempotent associated with
\(a_j\), and set \(u_j=d_{V_j}\). Since \(d_{X^2}=M\), the
integer-summand lemma gives \(u_j\in\ZZ_{>0}\).
Apply~\cite[Exercise~8.10.15]{EGNO} to the reverse ribbon category,
whose braiding and twist are the inverses on \(X\otimes X\) and
\(X\), respectively. This gives
\(\Tr(c_{X,X})=\theta_Xd_X\). Since \(X\) is simple, the partial
trace is scalar, and taking its trace determines that scalar. Thus
\[
  \operatorname{ptr}_2(c_{X,X})=\theta_X\id_X.
\]
Evaluating the full trace on the spectral decomposition gives~\eqref{eq:spectral-trace}.
\end{proof}

\begin{lemma}[Two eigenvalues]\label{lem:nine-two-eigenvalues}
Let \(V\) be simple in a braided fusion category, with \(M=d_V^2\)
an integer greater than four. If \(c_{V,V}\) has at most two
eigenvalues, then
\(M\) is a square and \(\gen V\) is weakly group-theoretical.
\end{lemma}

\begin{proof}
One eigenvalue is incompatible with the ribbon trace identity, since
it would give \(M=\sqrt M\). For two eigenvalues \(a,b\), let
\(u,v\) be their positive integral dimension weights. Thus
\[
 u+v=M,\qquad |ua+vb|^2=M.
\]
The roots of unity \(a,b\) consequently satisfy
\[
 t:=a/b+b/a=2-\frac{M(M-1)}{uv}.
\]
The number \(t\) is a rational algebraic integer in \([-2,2]\).
Since \(uv\le M^2/4\),
\[
 t\le -2+\frac4M<-1.
\]
Hence \(t=-2\), so \(a=-b\), and
\((u-v)^2=M\). In particular \(M\) is a square, with weights
\((M+\sqrt M)/2\) and \((M-\sqrt M)/2\).

The equality \(c_{V,V}^2=a^2\id\) says that \(V\) projectively
centralizes itself. It therefore centralizes \(VV^*\), by~\cite[Proposition~3.22]{DGNO}. Since \(V\) generates \(\gen V\),
the adjoint subcategory of \(\gen V\) lies in its M\"uger center.
Thus the adjoint subcategory is symmetric and hence weakly
group-theoretical. The universal grading gives the result by
closure under extensions.
\end{proof}

\section{The integral core and a restriction on dimensions}
\label{sec:descent}

To restrict the possible values of \(M=d_X^2\), we pass to the core
of the adjoint subcategory. There, a stabilizer acts freely on the
noninvertible constituents of a tensor product. Their dimensions
satisfy an additional restriction from the \(S\)-matrix.

Fix a simple \(X\) in a braided fusion category with \(M=d_X^2\in\ZZ\).
Set \(\E=\gen X\), \(A=XX^*\), and \(\D=\E_{\ad}=\gen A\).
By Lemma~\ref{lem:join}, \(\E\) has a largest weakly group-theoretical
fusion subcategory \(\mathcal H\). For a fusion subcategory
\(\mathcal K\) write \(V_{\mathcal K}\) for the sum of the full
isotypic components of \(V\) belonging to \(\mathcal K\). Put
\[
 b=d_{A_{\mathcal H}},\qquad
 \mathcal P=\{d\in\ZZ_{>1}:d\text{ has at least two distinct prime divisors}\}.
\]
The first few elements of \(\mathcal P\) are
\(6,10,12,14,15,18,20,21,22,24,26\).

\subsection{The pointed subcategory of the core}

Choose a maximal Tannakian subcategory
\(\mathcal T=\Rep(G)\subseteq\D\), possibly trivial, and consider
the de-equivariantization functor \(F:\E\to\E_G\).
By~\cite[Sections~4.4 and~5]{DGNO}, \(\E_G\) is a braided
\(G\)-crossed fusion category, with action \(T_g\), grading by
\(G\), and crossed braiding
\[
 U V\xrightarrow{\;\sim\;} T_g(V)U\quad
 \text{when }U\text{ has degree }g.
\]
The neutral component is braided. Under the equivalence
\(\E\simeq(\E_G)^G\), \(F\) forgets the equivariant structure.
It is dominant and preserves Frobenius--Perron dimensions. The image
of each simple consists of a single orbit of simples, all with the
same multiplicity~\cite[Corollary~2.13]{BN}.

The subcategory \(\D_G\subseteq\E_G\) is the full subcategory of
modules over the regular algebra of \(\mathcal T\) with underlying
objects in \(\D\). Its neutral component is
\[
 \B=(\D_G)_e=(\mathcal T'_{\D})_G,
\]
where the centralizer is taken in \(\D\)~\cite[Proposition~4.56(i)]{DGNO}. This is the core of \(\D\).
It is integral. Indeed, every simple \(W\) of \(\D_G\) occurs in
\(F(V)\) for some simple \(V\) of \(\D\). If the orbit of \(W\)
has size \(s\) and the common multiplicity is \(r\), then
\(d_W=d_V/(rs)\). By Lemma~\ref{lem:adjoint} this is rational, and
as an algebraic integer it belongs to \(\ZZ\).

\begin{lemma}\label{lem:core-pointed}
Every weakly group-theoretical fusion subcategory of \(\B\) is
pointed. The symmetric center \(\mathcal R\) of \(\B_{\pt}\)
is either \(\Vect\) or \(\mathrm{sVec}\).
\end{lemma}
\begin{proof}
The core is weakly anisotropic, meaning that no nontrivial
Tannakian subcategory is invariant under all braided
autoequivalences~\cite[Corollary~5.19]{DGNO}. The join of all
weakly group-theoretical subcategories is weakly group-theoretical
by Lemma~\ref{lem:join}. It is invariant under all braided
autoequivalences of \(\B\), hence is itself weakly anisotropic~\cite[Lemma~5.26]{DGNO}. Natale's theorem~\cite[Theorem~4.1]{NatCore} makes this integral join pointed.
The assertion about \(\mathcal R\) is~\cite[Proposition~5.28(ii)]{DGNO}.
\end{proof}

\begin{lemma}\label{lem:core-free}
Suppose \(\mathcal R\) centralizes a simple object \(Y\) of
\(\B\). No nontrivial invertible of \(\B\) fixes \(Y\). Moreover
\(d_Y=1\) or \(d_Y\in\mathcal P\).
\end{lemma}
\begin{proof}
An invertible fixing \(Y\) occurs in \(YY^*\), so it centralizes
\(\B_{\pt}\) by Lemma~\ref{lem:pointed-centralizes}. It lies in
\(\mathcal R\), whose only possible nonunit simple is a fermion
\(f\). Such a fermion cannot fix \(Y\), since
\(\theta_{fY}=-\theta_Y\).

To restrict \(d_Y\), we split off a nondegenerate pointed factor.
If \(\mathcal R\) is trivial, take \(\mathcal S_0=\B_{\pt}\).
Otherwise write the group \(P\) of invertibles additively. We claim
that \(f\notin2P\). If \(f=2a\), the quadratic twist on invertibles
gives \(\theta_{2a}=\theta_a^4=-1\). The monodromy of \(a\) with
\(2a\) is \(\theta_a^4\), contradicting \(f\in\mathcal R\).
The kernel of a character \(P\to\{\pm1\}\) factoring through
\(P/2P\) and taking \(f\) to \(-1\) is a complement to \(\gen f\).
Let \(\mathcal S_0\)
be the corresponding pointed subcategory. The monodromy pairing
on it is nondegenerate since its radical would lie in \(\mathcal R\).
In either case the nondegenerate factorization theorem~\cite[Theorem~3.13]{DGNO} gives
\[
  \B\simeq\mathcal S_0\boxtimes\mathcal B_0,\qquad
  (\mathcal B_0)_{\pt}=\mathcal R.
\]
Write \(Y=a\boxtimes Y_0\) and \(\mathcal J=\gen{Y_0}\).
Then \(d_Y=d_{Y_0}\) and \(\mathcal R\) centralizes \(\mathcal J\).
Every symmetric subcategory of \(\mathcal J\) is weakly
group-theoretical and hence pointed by Lemma~\ref{lem:core-pointed}.
In particular the M\"uger center of \(\mathcal J\) is pointed. Conversely, all
invertibles of \(\mathcal J\) lie in \(\mathcal R\) and are
transparent in \(\mathcal J\). Thus the center is
\(\mathcal J_{\pt}\), either \(\Vect\) or \(\mathrm{sVec}\).

Suppose \(d_Y=p^j>1\) for a prime \(p\). The character
\(\chi_{Y_0}\) on \(\mathcal J\) differs from the dimension
character. Otherwise the monodromy of \(Y_0\) with every simple
would have trace equal to the dimension of the tensor product.
Balancing makes its eigenvalues roots of unity, so positivity of
the dimensions would force every eigenvalue to be one. Then \(Y_0\)
would be transparent and thus invertible. Applying \(\chi_{Y_0}\)
to the regular element gives
\begin{equation}\label{eq:regular-vanishing}
 \sum_{V\in\Irr(\mathcal J)} d_V\chi_{Y_0}(V)=0.
\end{equation}
Indeed, multiplication by any \(W\) on the regular element has
eigenvalue \(d_W\), while some \(W\) has \(\chi_{Y_0}(W)\ne d_W\).

If \(p\nmid d_V\) and \(\chi_{Y_0}(V)\ne0\), the simples \(Y_0,V\)
in the integral braided category \(\mathcal J\) have coprime dimensions
and \(S_{Y_0V}\ne0\). Their monodromy is scalar~\cite[Lemma~7.1]{ENO}. Hence \(VV^*\) centralizes \(Y_0\) by~\cite[Proposition~3.22]{DGNO} and lies in the center of \(\mathcal J\).
It contains the unit once and cannot contain a transparent fermion,
since such a fermion cannot fix \(V\). Thus \(V\) is invertible.

If the center is trivial, the unit contributes one to~\eqref{eq:regular-vanishing} and every other term is divisible by
\(p\) in the ring of algebraic integers, a contradiction. If the
center is \(\mathrm{sVec}\), pair \(V\) with \(fV\). Balancing
makes this action free, and the two contributions agree because
\(\chi_{Y_0}(f)=1\). Cancel the common factor of two in~\eqref{eq:regular-vanishing} before reducing modulo \(p\). The
orbit of the unit now contributes one, giving the same contradiction
even for \(p=2\).
\end{proof}

\subsection{Passage to a cyclic subgroup}

Although the action of \(G\) may permute the simple constituents of
\(F(X)\), the degree of each constituent fixes its isomorphism class.
This allows us to lift one constituent at a time. Write
\[
 F(X)=r\bigoplus_{i=1}^s Z_i,\qquad
 k=rs,\qquad d_{Z_i}^2=M/k^2.
\]
The \(Z_i\) are distinct and form one orbit. Their squared dimension
is a rational algebraic integer, so \(k^2\mid M\). For \(Z=Z_i\)
of degree \(t\), the object \(ZZ^*\) is a summand of \(F(A)\)
and belongs to \(\B\).

\begin{lemma}\label{lem:cyclic-lift}
Set \(K=\gen t\). The simple \(Z\) has a simple lift
\(\widetilde Z\) of the same dimension to the braided category
\[
  \left(\bigoplus_{h\in K}(\E_G)_h\right)^K.
\]
Moreover, \(\mathcal R\) centralizes \(ZZ^*\) in \(\B\).
\end{lemma}
\begin{proof}
The crossed braiding gives \(ZZ^*\cong T_t(Z^*)Z\). Since the
unit occurs on the left, rigidity gives \(T_t(Z)\cong Z\).
Restricting the grading and action to \(K\) gives a braided
\(K\)-crossed category, whose equivariantization is braided~\cite[Section~4.4.4 and Theorem~4.44]{DGNO}. The obstruction to
equipping a \(K\)-invariant simple with an equivariant structure lies
in \(H^2(K,\CC^\times)\), which vanishes for cyclic \(K\).
Indeed, one can rescale the isomorphism for the generator to satisfy
the cyclic relation. This lifts \(Z\) to \(\widetilde Z\). The
forgetful tensor functor followed by inclusion in \(\E_G\) sends
\(\widetilde Z\) to \(Z\) and preserves its dimension.

The action preserves \(\B\) and its characteristic subcategory
\(\mathcal R\). If the fermion \(f\) exists, its isomorphism class
is fixed by \(K\). It therefore lifts to an invertible
\(\widetilde f\). By Lemma~\ref{lem:pointed-centralizes},
\(\widetilde f\) centralizes
\(\widetilde Z\widetilde Z^*\). Both underlying objects are
neutral, so their braiding after forgetting equivariance is the
ordinary neutral braiding by the definition of equivariantization~\cite[Section~4.4.4]{DGNO}. This proves the assertion.
\end{proof}

\begin{theorem}[Descent and a dimension obstruction]\label{lem:descent}
Suppose that \(\E\) is not weakly group-theoretical. For each
constituent \(Z\) of \(F(X)\) and its lift as above, the following hold.
\begin{enumerate}
\item The simple \(\widetilde Z\) of squared dimension \(M/k^2\)
generates a braided fusion category that is not weakly group-theoretical.
\item For \(L=\{a\in\Irr(\B_{\pt}):aZ\cong Z\}\) there are integers
\(n_1,\ldots,n_j\in\mathcal P\), \(j\ge1\), such that
\begin{equation}\label{eq:obstruction}
 M=k^2|L|(1+n_1+\cdots+n_j).
\end{equation}
\item If \(k=1\), then \(\mathcal T\) is central in \(\D\),
\(\B=\D_G\), and \(b=|L|\). Every simple of \(\D\) outside
\(\mathcal H\) has dimension in \(\mathcal P\). Every noninvertible
simple of \(\B\) has dimension in \(\mathcal P\), and the group of
invertibles of \(\B\) acts freely on its simples.
\end{enumerate}
\end{theorem}
\begin{proof}
First we show that \(ZZ^*\) has a noninvertible constituent.
Otherwise \(Z_i Z_i^*\) would be a sum of invertibles for each
\(i\), since the \(Z_i\) form one orbit. The crossed braiding and
\(T_t(Z)\cong Z\) give \(ZZ^*\cong Z^*Z\), so the same would hold
for \(Z_i^*Z_i\). For any word \(W=UV\) in the \(Z_i\) and their
duals, with \(U\) homogeneous of degree \(g\), we have
\[
  WW^*=U(VV^*)U^*\cong T_g(VV^*)UU^*.
\]
Induction now shows that \(WW^*\) would be a sum of invertibles
for every such word. By dominance, every simple of \(\E_G\) is
a summand of one of these words. Thus \((\E_G)_{\ad}\) would be
pointed, making \(\E_G\) nilpotent and its equivariantization
\(\E\) weakly group-theoretical, a contradiction.

If \(\gen{\widetilde Z}\) were weakly group-theoretical, so would
be its tensor image \(\gen Z\) and the fusion subcategory
\(\gen{ZZ^*}\subseteq\B\). Lemma~\ref{lem:core-pointed} would make
the latter pointed, contrary to what we have just proved. This
establishes (i).

The invertible constituents of \(ZZ^*\) are precisely \(L\), each
once. Left multiplication by \(L\) preserves \(ZZ^*\), including
multiplicities. By Lemmas~\ref{lem:cyclic-lift} and
\ref{lem:core-free}, all its other constituents have dimensions in
\(\mathcal P\) and lie in free \(L\)-orbits. Let \(n_1,\ldots,n_j\)
be the dimensions of representatives of these orbits, repeated
according to multiplicity. We have \(j\ge1\). Summing dimensions gives
\(M/k^2=|L|(1+\sum_i n_i)\), proving (ii).

If \(k=1\), then \(F(A)=ZZ^*\) is neutral. Proposition~4.56(i)
of~\cite{DGNO} gives \(A\in\mathcal T'_{\D}\), hence
\(\D=\mathcal T'_{\D}\). Now \(\B=\D_G=\gen{F(A)}\), and
\(\mathcal R\) centralizes \(\B\) by Lemma~\ref{lem:cyclic-lift}.
Lemma~\ref{lem:core-free} applies throughout \(\B\).

For every simple \(V\) of \(\D\) we claim that
\[
 V\in\mathcal H\quad\Longleftrightarrow\quad F(V)\in\B_{\pt}.
\]
Indeed, if \(V\in\mathcal H\), the tensor image of \(\gen V\) is
weakly group-theoretical and thus pointed by Lemma~\ref{lem:core-pointed}.
Conversely, if \(F(V)\in\B_{\pt}\), then \(V\) lies in
\((\B_{\pt})^G\), a weakly group-theoretical subcategory of \(\D\).
For \(V\notin\mathcal H\), the single orbit supporting \(F(V)\)
therefore consists entirely of noninvertibles. Its members have a
common dimension in \(\mathcal P\), so their total dimension with
multiplicities, \(d_V\), also lies in \(\mathcal P\). In particular,
the pointed part of \(F(A)\) is \(F(A_{\mathcal H})\), of dimension
\(|L|\). Thus \(b=|L|\), proving (iii).
\end{proof}

\begin{remark}\label{rem:no-divisor}
Let \(\mathcal N\) be the set of integers of the form
\(1+n_1+\cdots+n_j\) with \(j\ge1\) and all \(n_i\in\mathcal P\).
If no divisor of \(M\) lies in \(\mathcal N\), then every simple
of squared dimension \(M\) generates a weakly group-theoretical
subcategory. For later reference,
\[
 \mathcal N\cap[1,26]=
 \{7,11,13,15,16,17,19,21,22,23,25,26\}.
\]
This list follows by adding elements of \(\mathcal P\) up to a
total of \(25\). For example the odd totals in this range are
\(15,21,25\).
\end{remark}

\section{Restriction of the internal endomorphism algebra}
\label{sec:complement}

Keep \(M=d_X^2\in\ZZ\), \(\E=\gen X\), and \(A=XX^*\) as in
Section~\ref{sec:descent}. We now allow \(\mathcal H\) to be
\emph{any} fusion subcategory of \(\E\). Put
\[
 B=A_{\mathcal H},\qquad b=d_B.
\]
The object \(B\) represents \(T\mapsto\Hom(TX,X)\) on \(\mathcal H\).
Its dimension controls both the part of \(X^2\) in \(\mathcal H\)
and the dimension of a second summand of \(A\).

\begin{theorem}[Restriction and complementary dimension]
\label{thm:complement}
For every \(\mathcal H\) as above,
\begin{equation}\label{eq:complement}
 b\mid M,\qquad d_{(X^2)_{\mathcal H}}\in\{0,b\}.
\end{equation}
Moreover, \(A\) has a direct summand \(C\) containing the unit exactly
once and satisfying \(d_C=M/b\). One may take \(C=X^*\otimes_B X\)
up to the identification of \(X^*X\) with \(XX^*\).
\end{theorem}

\begin{proof}
We first construct the summand \(C\). Use the positive spherical
structure and suppress the pivotal identifications. With
\(\mathrm{ev}_X:X^*X\to\one\) and
\(\mathrm{coev}_X:\one\to XX^*\), write a tilde for the evaluation
and coevaluation in the opposite order. The matrix algebra \(A\) has
unit \(\eta=\mathrm{coev}_X\), multiplication
\(m=\id_X\otimes\mathrm{ev}_X\otimes\id_{X^*}\), and normalized trace
\(\epsilon=d_X^{-1}\widetilde{\mathrm{ev}}_X\).
Since \(B\otimes B\) belongs to \(\mathcal H\), the product on \(A\)
restricts to a unital product on \(B\). We use the same letters for the
restricted structure maps.

The pairing \(\beta=\epsilon m\) on \(A\) is nondegenerate, with
inverse copairing
\[
 e_A=d_X(\id_X\otimes\widetilde{\mathrm{coev}}_X
                 \otimes\id_{X^*})\mathrm{coev}_X.
\]
Indeed, under \(A^*\cong A\) these are the evaluation and coevaluation
of \(A\) scaled by \(d_X^{-1}\) and \(d_X\), respectively. In
particular, \(\beta(f\otimes\id_A)e_A=\Tr_A(f)\) for \(f\in\End(A)\).
The full isotypic projection \(p:A\to A\) onto \(B\) is orthogonal for
\(\beta\), since a simple in \(\mathcal H\) cannot pair with one
outside it. Hence the restricted pairing has inverse
\(e=(p\otimes p)e_A\) in \(B\otimes B\) and
\(\beta e=\Tr_A(p)=b\). As \(\Hom(\one,B)=\CC\eta\) and
\(\epsilon\eta=1\), this gives \(me=b\eta\).

By associativity, \(\beta(m\otimes\id)=\beta(\id\otimes m)\).
Contracting with the inverse pairing gives
\[
 (m\otimes\id)(\id\otimes e)=(\id\otimes m)(e\otimes\id).
\]
Thus \(e/b\) is a separability element. Let
\(r:X^*B\to X^*\) and \(\ell:BX\to X\) be the two contraction actions
inherited from \(A\). The endomorphism
\[
 P=b^{-1}(r\otimes\ell)(\id_{X^*}\otimes e\otimes\id_X)
 \quad\text{of }X^*X
\]
is balanced by the preceding identity, that is,
\(P(r\otimes\id_X)=P(\id_{X^*}\otimes\ell)\).
Every balanced map \(f\) out of \(X^*X\) satisfies \(fP=f\)
since \(me=b\eta\). In particular \(P^2=P\), and its image realizes
\(C=X^*\otimes_B X\). Evaluation is balanced, so \(C\) contains
\(\one\), necessarily once.

Taking the partial traces over \(X^*\) in \(r\) and over \(X\)
in \(\ell\) gives two maps \(B\to\one\). Both are \(d_X\epsilon\),
since \(\Hom(B,\one)\) is one-dimensional and both maps take the
value \(d_X\) on \(\eta\). Consequently
\[
 d_C=\Tr(P)=\frac{d_X^2}{b}(\epsilon\otimes\epsilon)e
     =\frac{M}{b}.
\]
Here \((\epsilon\otimes\id)e=\eta\) follows by inserting the unit
into the inverse-pairing identity. Since \(X^*X\cong A\) is integral,
both \(b\) and \(M/b\) are integers.

To compute the part of \(X^2\) in \(\mathcal H\), let
\(R=\sum_{T\in\Irr(\mathcal H)}d_T T\) in the real Grothendieck
ring of \(\E\). The matrix \(N_R\) of multiplication by \(R\) is
symmetric since \(R^*=R\). By Frobenius reciprocity,
\[
  (N_R)_{UV}=\sum_{T\in\Irr(\mathcal H)}d_T\pair{TV}U
     =d_{(UV^*)_{\mathcal H}}.
\]
Since \(R^2=\FPdim(\mathcal H)R\), the only possible eigenvalues
are zero and \(\FPdim(\mathcal H)\). On each connected block
the latter eigenvalue has positive eigenvector \((d_U)\) and
is simple by the Perron--Frobenius theorem. The block thus has
entries proportional to \(d_Ud_V\). If \((X^2)_{\mathcal H}\ne0\),
then \(X,X^*\) lie in the same block. Since \(d_X=d_{X^*}\),
we obtain \((N_R)_{X,X^*}=(N_R)_{X,X}=b\).
\end{proof}

\begin{remark}
The subobjects \(B\) and \(C\) share the unique copy of \(\one\)
in \(A\). If \(G[X]\) is trivial, then \(M/b\ne2\). Otherwise
\(C\) would contain a second invertible summand of \(A\).
\end{remark}

For the maximal weakly group-theoretical subcategory \(\mathcal H\)
of Section~\ref{sec:descent}, the equality \(b=M\) is equivalent
to weak group-theoreticity of \(\E\). Indeed \(b=M\) means that
\(\D\subseteq\mathcal H\), and \(\E\) is a finite group extension
of \(\D\).

\subsection{Reduction by a prime-order stabilizer}

\begin{lemma}\label{lem:general-stabilizer}
If \(g\in G[X]\) has prime order \(l\) and twist one, then
\(l^2\mid M\). In this case \(\E\) is weakly group-theoretical
provided every simple of squared dimension \(M/l^2\) in a braided
fusion category generates a weakly group-theoretical subcategory.
If \(g\in G[X]\) is an involution of twist \(-1\), the same
implication holds with \(M/2\) in place of \(M/l^2\).
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pointed-centralizes}, the category generated by
\(G[X]\) is symmetric. Its positive twist takes values in
\(\{\pm1\}\) and is trivial on elements of odd order. Suppose first
that \(\theta_g=1\). Balancing and \(gX\cong X\) show that \(g\)
centralizes \(X\), so \(\gen g\) is a central Tannakian subcategory
of \(\E\). Let \(F\) be the corresponding braided
de-equivariantization. By adjunction with the forgetful functor
from modules over the regular algebra \(\bigoplus_{j=0}^{l-1}g^j\),
\[
  \dim\End(F(X))=\sum_{j=0}^{l-1}\dim\Hom(X,g^jX)=l.
\]
By~\cite[Corollary~2.13]{BN}, \(F(X)\) consists of one orbit of
size \(s\) with common multiplicity \(r\). Hence \(sr^2=l\).
Primality forces \(s=l\) and \(r=1\). Each constituent has squared
dimension \(M/l^2\), a rational algebraic integer, proving the
divisibility. These constituents generate the quotient by dominance,
so the assertion follows by Lemma~\ref{lem:join} and
equivariantization.

Now suppose \(g\) is an involution of twist \(-1\). In a braided
Ising category take the simple \(\sigma\) of dimension \(\sqrt2\),
with \(\sigma^2=\one+\psi\) and \(\psi\) a fermion fixing \(\sigma\)~\cite[Appendix~B]{DGNO}. Then \(g\boxtimes\psi\) fixes
\(V=X\boxtimes\sigma\) and has twist one. The first case applied
to \(V\) reduces its squared dimension \(2M\) to \(M/2\).
Since \(VV^*\) contains \(XX^*\boxtimes\one\), the category
\(\gen V\) contains \(\E_{\ad}\boxtimes\Vect\). Closure under
subcategories and extensions gives the claim for \(\E\).
\end{proof}

\section{Trace identities and small dimensions}\label{sec:small}

In the applications below, \(X\) is a simple object of a complex
braided fusion category with \(d_X^2\in\ZZ\). We set \(M=d_X^2\), \(\E=\gen X\),
\(A=XX^*\) and \(\D=\E_{\ad}\). We take \(\mathcal H\) to be the
largest weakly group-theoretical subcategory of \(\E\) and put
\(b=d_{A_{\mathcal H}}\). The obstruction in
Theorem~\ref{lem:descent} restricts the dimensions in \(A\), whereas
the ribbon trace restricts those in \(X^2\). Rigidity and the braiding
relate the two decompositions by
\begin{equation}\label{eq:norm-square}
 \dim\End(X^2)=\pair{\one}{X^2(X^*)^2}
             =\pair{\one}{A^2}=\dim\End(A).
\end{equation}
Each side is the sum of the squares of the simple multiplicities.
In particular it bounds the number of simple summands counted with
multiplicity, and hence the number of distinct braid eigenvalues.

\begin{theorem}\label{thm:small-interval}
A simple object of squared dimension in
\[
 \{1,2,3,4,5,6,8,9,10,12,16,18,20,24\}
\]
generates a weakly group-theoretical fusion subcategory.
\end{theorem}
\begin{proof}
For every displayed value other than sixteen, no divisor belongs to
\(\mathcal N\) in Remark~\ref{rem:no-divisor}. For sixteen the
only possible such divisor is sixteen itself. A counterexample
would thus have \(k=b=1\) in Theorem~\ref{lem:descent}.
All nonunit dimensions in \(A\) would belong to \(\mathcal P\)
and sum to fifteen, forcing a single summand of dimension fifteen.
Thus \(\dim\End(X^2)=2\) by~\eqref{eq:norm-square}, contrary to
Lemma~\ref{lem:nine-two-eigenvalues}.
\end{proof}

\subsection{The trace and the twist sum}
Choose a decomposition \(X^2=\bigoplus_{j=1}^r V_j\) into simple
summands by diagonalizing the normalized self-braiding
\(R_X=\theta_X^{-1}c_{X,X}\) on each multiplicity space. Let
\(\lambda_j\) be the eigenvalue on \(V_j\) and \(w_j=d_{V_j}\) its
weight. Both the weights and the phases may repeat.
Lemma~\ref{lem:spectral} gives
\begin{equation}\label{eq:copytrace}
 \sum_{j=1}^r w_j=M,\qquad \sum_{j=1}^r w_j\lambda_j=\sqrt M.
\end{equation}
For the twist sum on \(A\) we have
\begin{equation}\label{eq:twentyfive-twists}
 L:=\sum_{V\in\Irr(\D)}\pair V A d_V\theta_V
   =\sum_{j=1}^r w_j\lambda_j^{-2},
 \qquad |L|^2=M\chi_X(A).
\end{equation}
Indeed, balancing gives \(S_{X,X^*}=\theta_X^{-2}L\) and
\(S_{XX}=\theta_X^2\sum_j w_j\lambda_j^2\). The first identity
follows from \(S_{X,X^*}=\overline{S_{XX}}\), and the second from
\(\chi_X(A)=|\chi_X(X)|^2\). In particular,
\(\theta_X^2\overline L/\sqrt M=\chi_X(X)\) is an algebraic integer.

Write \(\mu_n\) for the group of \(n\)-th roots of unity. Unless
a prime ideal is specified, congruences modulo an integer are taken
in the ring of algebraic integers. We will use the following norm
argument repeatedly. If all conjugates of an algebraic integer have
modulus at most one and one has modulus strictly less than one,
the integer is zero. Otherwise its absolute norm would be a positive
integer less than one.

\begin{lemma}\label{lem:nine-mann-four}
In a vanishing relation with at most four roots of unity, nonzero
rational coefficients and no proper nonempty vanishing subsum,
every ratio of two of the roots is a sixth root of unity.
\end{lemma}
\begin{proof}
This is the length-four case of Mann's theorem~\cite{Mann1965}.
\end{proof}

\subsection{Dimension five}
Theorem~\ref{thm:small-interval} places every simple of integral
dimension at most four in \(\mathcal H\). In dimension five the
obstruction still allows six partitions. The twist sum eliminates
them by comparing the trace with the twists of self-dual summands.

\begin{theorem}\label{thm:twentyfive}
Every simple object of dimension five generates a weakly
group-theoretical fusion subcategory.
\end{theorem}

\begin{proof}
Suppose otherwise. The only divisor of \(25\) belonging to
\(\mathcal N\) is \(25\), so \(k=b=1\) in
Theorem~\ref{lem:descent}. Thus all nonunit constituents of
\(A=XX^*\) have dimensions in \(\mathcal P\). Write
\(\mathcal L=\D_G\) for the braided quotient in that theorem.
The image of each nonunit simple in \(A\) is a sum of
noninvertible simples of a common dimension dividing the original
one. The braided quotient preserves the twists for the positive ribbon structures.
Indeed, the regular algebra of the central Tannakian subcategory
has trivial twist, so the twist descends to modules and the
resulting dimensions are positive.

Counting simple summands with multiplicity, we obtain the following
partitions of the nonunit dimension \(24\) of \(A\).
\[
 (24),\quad (6,18),\quad (10,14),\quad (12,12),\quad
 (6,6,12),\quad (6,6,6,6).
\]
The partition \((24)\) gives \(\dim\End(X^2)=\dim\End(A)=2\)
and is excluded by Lemma~\ref{lem:nine-two-eigenvalues}.

\emph{The partition \((10,14)\).}
Here \(\dim\End(X^2)=3\), so \(X^2\) has three pairwise
nonisomorphic simple constituents. By
Lemma~\ref{lem:nine-two-eigenvalues} their eigenvalues are distinct.
The possible spectra, up to permutation, have weights
\((5,10,10)\) and phases
\[
 (1,t,-t)\quad\text{or}\quad(-1,-\omega,-\omega^2),
 \qquad \omega=e^{2\pi i/3},
\]
where \(t\) is a root of unity. Indeed, if the relation
\(\sum_j w_j\lambda_j-5=0\) splits into pairs, one term has weight
five and phase one. The other two cancel. In a minimal relation
Lemma~\ref{lem:nine-mann-four} puts all phases in \(\mu_6\).
The imaginary parts force the same total weight above and below
the real axis. As \(25\) is odd and the phases are distinct, exactly
one phase \(\varepsilon\) is real and the other two have a common
weight \(m\). Opposite phases give the first spectrum. Otherwise
\(\varepsilon(25-2m)\pm m=5\) has just one solution with positive
integral weights, namely \(\varepsilon=-1\) and \(m=10\) with
the plus sign.

Thus \(L=5+20t^{-2}\) or \(L=-5\).
Writing \(L=1+10\theta+14\phi\), reduction modulo five makes
\((1-\phi)/5\) an algebraic integer. All its conjugates have
modulus less than one, so \(\phi=1\) by the algebraic norm.
The second value of \(L\) would give \(\theta=-2\). The first
gives \(1+\theta=2t^{-2}\), hence \(\theta=t^{-2}=1\),
contradicting distinctness of the three eigenvalues.

\emph{Partitions with all parts divisible by six.}
The category \(\E\) is integral by Lemma~\ref{lem:integer} applied
to tensor words in \(X,X^*\). For every nonunit simple \(V\subset A\)
in the remaining partitions, \(d_V\) is coprime to five. Hence
\(\chi_X(V)=0\). Otherwise \(V\) projectively centralizes \(X\)
by~\cite[Lemma~7.1]{ENO}, so it centralizes \(\D=\gen{XX^*}\)
by~\cite[Proposition~3.22]{DGNO}. Then \(V\) would belong to the symmetric center of \(\D\)
and hence to \(\mathcal H\), contradicting \(b=1\). It follows from~\eqref{eq:twentyfive-twists} that \(L\overline L=25\).
Every cyclotomic conjugate of \(L\) has modulus five, since
complex conjugation commutes with all cyclotomic automorphisms.
Now \((L-1)/6\) is a nonzero algebraic integer, all of whose
conjugates have modulus at most one. The norm forces equality, and
\(|L-1|=6\) gives \(L=-5\). In particular the four twists, each
listed with weight \(d_V/6\) per copy of \(V\ne\one\), sum to
\(-1\). The partition \((6,18)\) is impossible, since
\(\theta+3\phi=-1\) cannot hold for unit complex numbers.

\emph{Self-dual summands.}
We claim that every self-dual simple \(V\subset A\) of dimension
six satisfies \(\theta_V^4=1\). The object
\(U=F(V)\) is simple of dimension six, because no proper divisor
of six can occur among the noninvertible simple dimensions of
\(\mathcal L\). It is self-dual and \(\theta_U=\theta_V\).
The invertibles of \(\mathcal L\) act freely by
Theorem~\ref{lem:descent}(iii).
Consequently \(U^2\) contains precisely one invertible, the unit.
Every other summand has dimension at least six and is not of
prime-power dimension. The partitions of \(35\) allowed by these
conditions are
\[
 (35),\quad(15,20),\quad(14,21),\quad
 (6,14,15),\quad(10,10,15).
\]
Indeed, there is exactly one odd part, necessarily \(15,21,33\)
or \(35\), and \(33\) leaves only two.
Let \(a\) be the eigenvalue of \(\theta_U^{-1}c_{U,U}\) on
the unit. Balancing gives \(a^2=\theta_U^{-4}\), so it is
enough to show \(a=\pm1\).

In the first three partitions and the last, the other weights have
a common divisor \(q\) equal to \(7,5,7,5\), respectively.
The trace equation gives \(a\equiv6\equiv\pm1\pmod q\).
A difference of two roots of unity divisible by an integer greater
than two vanishes by the norm argument above.
For the remaining partition write the trace as
\[
 a+6x+14y+15z=6.
\]
Modulo seven this gives \(a-x+z+1\equiv0\). All conjugates of
the left hand side have modulus at most four, so it vanishes.
Substitution yields \(x+2(y+z)=1\). Thus \((1-x)/2\) is an
algebraic integer whose conjugates have modulus at most one, whence \(x=1\) or
\(x=-1\) by the same norm argument. If \(x=-1\), then
\(a+z=-2\), so \(a=z=-1\), forcing \(y=2\).
Hence \(x=1\), \(y=-z=a\). The twist sum on \(U^2\) is
\(a^{-2}(6+30a^2)\) by balancing. Applying the first identity
of~\eqref{eq:twentyfive-twists} to \(U\) gives
\[
 a^{-2}(6+30a^2)=6+30a^{-2}.
\]
This proves \(a^2=1\) and establishes the claim.

Since \(A\cong A^*\), non-self-dual simples occur in dual pairs
with equal twists. Reduce the sum of the four twists modulo a prime
above two. Each twelve-dimensional summand contributes twice,
as does each dual pair of six-dimensional summands. The remaining
entries come from an even number of self-dual six-dimensional
summands, counted with multiplicity. Their twists are fourth roots
of unity by the claim and reduce to one. Thus the sum reduces to
zero, contradicting its value \(-1\).
\end{proof}

\section{Prime conductors and the factor two}\label{sec:prime}

Grouping the phases in~\eqref{eq:copytrace} by the prime-power parts
of their orders gives a lower bound on the number of simple summands
of \(X^2\), and hence on the contribution of small summands.

Write \(\zeta_n=e^{2\pi i/n}\). For an odd prime \(p\), let
\(\chi_p\) be the Legendre symbol, extended by \(\chi_p(0)=0\), and
put \(\kappa_p=\chi_p(-1)\). The quadratic Gauss sum satisfies
\begin{equation}\label{new:eq:gauss-square}
 \tau_p=\sum_{j=1}^{p-1}\chi_p(j)\zeta_p^j,\qquad
 \tau_p^2=\kappa_p p.
\end{equation}
For this identity and the cyclotomic degree formula, see~\cite[Theorems~24.11 and~24.14]{ST}. Choose
\begin{equation}\label{new:eq:epsilon}
 \varepsilon_p\in\{1,-1,i,-i\},\qquad
 \varepsilon_p\tau_p=\sqrt p.
\end{equation}

\begin{lemma}\label{lem:columns}
For an odd prime \(p\), every expression for \(\sqrt p\) as a sum of
rational multiples of roots of unity has at least \((p+1)/2\) terms.
For \(\sqrt{2p}\) at least \(p+1\) terms are required.
Both bounds are sharp.
\end{lemma}

\begin{proof}
Take a common multiple \(p^a m\) of the orders of the roots, with
\(4\mid m\), \((p,m)=1\) and \(a\ge1\). Write \(z=\zeta_{p^a}\),
\(s=p^{a-1}\) and \(K=\QQ(\zeta_m)\). Each root has a unique
expression \(\eta z^v\) with \(\eta\in\mu_m\) and \(0\le v<p^a\).
Collect terms with the same exponent \(v\) in a common column.

More generally, let the sum be \(c\sqrt p\) for \(c\in K^\times\).
The column sums after removing \(z^v\) are the coefficients of a
polynomial \(P\in K[T]\) of degree less than \(p^a\) satisfying
\(P(z)=c\sqrt p\). The minimal polynomial of \(z\) over \(K\) is
\(\sum_{j=0}^{p-1}T^{js}\). Thus
\[
 P(T)-c\varepsilon_p\sum_{j=1}^{p-1}\chi_p(j)T^{js}
  =H(T)\sum_{j=0}^{p-1}T^{js},\qquad \deg H<s.
\]
In particular, the coefficients of \(P\) at exponents \(js\) are
\begin{equation}\label{new:eq:prime-column}
 H(0)+c\varepsilon_p\chi_p(j),\qquad 0\le j<p.
\end{equation}
We call these the distinguished columns. The three values
\(0,1,-1\) of \(\chi_p\) occur \(1,(p-1)/2,(p-1)/2\) times,
respectively. At most one of the three coefficient values can
vanish, so at least \((p+1)/2\) columns require a term.

For the factor two we give the argument for any odd square-free
\(n>1\). Put \(\tau_n=\prod_{p\mid n}\tau_p\) and
\(\kappa_n=\prod_{p\mid n}\kappa_p\). Choose a common multiple
\(2^a m\) of the orders with \(m\) odd, \(n\mid m\) and \(a\ge3\).
Now set \(z=\zeta_{2^a}\) and \(s=2^{a-3}\). The powers
\(1,z,\ldots,z^{4s-1}\) form a basis over \(\QQ(\zeta_m)\).
Since \(z^{4s}=-1\), each root contributes to just one basis
coefficient, with a phase in \(\mu_{2m}\). For some
\(\delta\in\{1,-1\}\) we have
\begin{equation}\label{new:eq:dyadic-coefficients}
 \sqrt{2n}=\delta\tau_n(z^s-\kappa_n z^{3s}).
\end{equation}
Indeed, \(\sqrt n/\tau_n\) is real for \(\kappa_n=1\) and purely
imaginary for \(\kappa_n=-1\), while
\(z^s-z^{3s}=\sqrt2\) and \(z^s+z^{3s}=i\sqrt2\).
The coefficients at \(s\) and \(3s\) therefore give two disjoint
expressions for \(\sqrt n\) after multiplication by suitable fourth
roots of unity. The rational weights are unchanged.

Taking \(n=p\) gives the lower bound \(p+1\). The identities
\(\tau_p=1+2\sum_{\chi_p(j)=1}\zeta_p^j\) and
\(\sqrt2=\zeta_8+\zeta_8^{-1}\), together with~\eqref{new:eq:epsilon}, attain both bounds.
\end{proof}

\begin{lemma}\label{lem:smallmass}
Let \(X\) be simple with \(M=d_X^2\in\ZZ\) and trivial stabilizer.
Suppose \(\E=\gen X\) is not weakly group-theoretical. Let
\(\mathcal H\) be its largest weakly group-theoretical subcategory
and \(b=d_{(XX^*)_{\mathcal H}}\). In~\eqref{eq:copytrace} put
\(s=\sum_{w_j\le3}w_j\). Then
\begin{equation}\label{eq:smallmass}
 b\ \ge\ d_{(X^2)_{\mathcal H}}\ \ge\ s\ \ge\ 4r-M-2.
\end{equation}
\end{lemma}

\begin{proof}
The first inequality follows from Theorem~\ref{thm:complement}.
The second follows from Theorem~\ref{thm:small-interval}, since
all simples of dimensions one, two and three belong to \(\mathcal H\).
At most one weight equals one by Lemma~\ref{lem:invertible-square}. If \(h\) weights are at
least four, then \(s\ge2(r-h)-1\) and
\(M\ge s+4h\ge2r+2h-1\). Eliminating \(h\) proves the last bound.
\end{proof}

\begin{corollary}\label{new:cor:prime-solvability}
For every odd prime \(p\), simple objects of squared dimension
\(p\) or \(2p\) generate weakly group-theoretical subcategories.
\end{corollary}

\begin{proof}
In a counterexample we would have \(b<M\). No odd prime can
divide \(|G[X]|\), since its square would divide \(M\) by
Lemma~\ref{lem:general-stabilizer}. For \(M=p\) the stabilizer is
therefore trivial by~\eqref{eq:stabilizer-divides}.
Lemmas~\ref{lem:columns} and~\ref{lem:smallmass} give
\(b\ge2(p+1)-p-2=p\), a contradiction.

For \(M=2p\), a stabilizing involution would have twist \(-1\)
and reduce the problem to \(M=p\) by
Lemma~\ref{lem:general-stabilizer}. The stabilizer is again
trivial, so \(b\ge4(p+1)-2p-2>2p\), also impossible.
\end{proof}

\section{Two distinct odd prime factors}\label{sec:twoprimes}

For two odd primes the coefficients form a rectangular array.
Taking differences in both indices removes the ambiguity in the
coefficients of a cyclotomic expansion. When one prime is three,
we also use integrality of the trace weights.

\begin{lemma}[Two odd prime conductors]\label{lem:pq-support}
Let \(5\le p<q\) be primes. Every expression for \(\sqrt{pq}\) as
a sum of \(r\) rational multiples of roots of unity satisfies
\[
 r\ge\frac{(p+1)(q+1)}4.
\]
This bound is sharp.
\end{lemma}

\begin{proof}
Choose a common conductor \(p^a q^c m\), with \(a,c\ge1\),
\((m,pq)=1\) and \(4\mid m\). Work over \(K=\QQ(\zeta_m)\).
Retain the terms whose exponents at \(p^a\) and \(q^c\) are
multiples of \(p^{a-1}\) and \(q^{c-1}\), respectively. Their sum
is still \(\sqrt{pq}\). Indeed, the monomials
\(\zeta_{p^a}^{u}\zeta_{q^c}^{v}\) with \(0\le u<p^{a-1}\) and
\(0\le v<q^{c-1}\) form a basis over \(K(\zeta_p,\zeta_q)\) by the
degree formula. The retained terms give the coefficient of one,
and \(\sqrt{pq}\) belongs to this base field by~\eqref{new:eq:epsilon}.

Divide by \(\varepsilon_p\varepsilon_q\) and collect coefficients.
This gives an array \((c_{ij})\) over \(K\), indexed by
\(\mathbb F_p\times\mathbb F_q\), with at most \(r\) nonzero entries
and
\[
 \sum_{i,j}c_{ij}\zeta_p^i\zeta_q^j
    =\sum_{i,j}\chi_p(i)\chi_q(j)\zeta_p^i\zeta_q^j.
\]
Consequently
\begin{equation}\label{eq:pq-array}
 c_{ij}=\chi_p(i)\chi_q(j)+u_i+v_j.
\end{equation}
Indeed, the arrays \((u_i+v_j)\) belong to the kernel of
evaluation and form a space of dimension \(p+q-1\). The rank
is \((p-1)(q-1)\) by the degree formula, so these arrays exhaust
the kernel.

Put \(k=(p-1)/2\) and \(l=(q-1)/2\). For each character value
\(+, -, 0\) choose one row and one column independently and
uniformly from the corresponding classes. In the resulting
\(3\times3\) array give the rows weights \(k,k,1\) and the columns
weights \(l,l,1\), in that order. Count each nonzero entry with
the product of its row and column weights. Its probability of
selection is the reciprocal of this product, so the expected count
equals the size of the support of the original array.

For every choice of representatives,
\[
 c_{+,+}-c_{+,-}-c_{-,+}+c_{-,-}=4
\]
by~\eqref{eq:pq-array}. If at least two of these four entries
are nonzero, the count is at least \(2kl\ge(k+1)(l+1)\) since
\(k\ge2\) and \(l\ge3\). If exactly one is nonzero, interchange
the signs in either index as needed to move that entry to
\((+,+)\), multiplying the array by \(-1\) for each interchange
to preserve the mixed difference. The three zero entries now give
\[
 c_{0,+}-c_{0,-}=c_{+,0}-c_{-,0}=2.
\]
The two pairs contribute at least \(l\) and \(k\), respectively.
If either pair has two nonzero entries, the desired bound follows.
Otherwise \(c_{0,-},c_{-,0}\in\{0,-2\}\), so~\eqref{eq:pq-array} gives
\[
 c_{0,0}=1+c_{0,-}+c_{-,0}\ne0.
\]
Thus the count is at least \(kl+k+l+1\) in every case. Taking
expectations proves the bound. Multiplying the two sharp prime
expressions in Lemma~\ref{lem:columns} gives equality.
\end{proof}

\begin{lemma}[The prime three]\label{lem:three-q}
Let \(q\ge5\) be prime. If \(\sqrt{3q}\) is a sum of \(r\) positive
integer multiples of roots of unity, then \(r\ge q\). If \(r=q\),
one weight is one and the other \(q-1\) weights are two.
\end{lemma}

\begin{proof}
Use the \(q\)-primary columns of~\eqref{new:eq:prime-column}
with a conductor divisible by \(12q\). The distinguished columns
have values \(z,z+v,z-v\) with multiplicities
\(1,(q-1)/2,(q-1)/2\), where \(v=\varepsilon_q\sqrt3\).
If one value vanishes, at least \((q+1)/2\) columns have modulus
\(\sqrt3\) or \(2\sqrt3\). Each requires at least two terms, since
a single term has integral modulus. This gives \(r\ge q+1\).

Otherwise \(r\ge q\), with equality only if every distinguished
column contains a single term. In that case
\[
 a=|z|,\qquad b=|z+v|,\qquad c=|z-v|
\]
are positive integers. Let \(t\) be the ratio of the phases of \(z\) and
\(z+v\). Then \((a^2+b^2-3)/(ab)=t+t^{-1}\) is a rational
algebraic integer, hence an integer.
It is at most two, and equality would give \((a-b)^2=3\).
Thus \(3\ge a^2+b^2-ab=(a-b)^2+ab\), which implies
\(a,b\le2\). Applying the same argument to \(a,c\) gives
\(c\le2\). Now \(b^2+c^2=2a^2+6\) forces \(a=1\) and \(b=c=2\).
\end{proof}

\begin{theorem}\label{thm:two-odd-primes}
Let \(p<q\) be distinct odd primes and \(M=pq\) or \(2pq\).
Every simple object \(X\) of squared dimension \(M\) generates
a weakly group-theoretical fusion category.
\end{theorem}

\begin{proof}
Suppose there is a counterexample. Then \(b\) is a proper divisor
of \(M\) by Theorem~\ref{thm:complement} and the discussion
following it. No odd prime divides \(|G[X]|\) by square-freeness
and Lemma~\ref{lem:general-stabilizer}.

First let \(M=pq\). The stabilizer is trivial by~\eqref{eq:stabilizer-divides}. If \(p\ge5\), then~\eqref{eq:smallmass} and Lemma~\ref{lem:pq-support} give
\(b\ge p+q-1>q\). If \(p=3\), the equality case of
Lemma~\ref{lem:three-q} would have total weight \(2q-1\ne3q\).
Hence \(r\ge q+1\) and \(b\ge q+2\). Both conclusions contradict
\(b\le q\).

Now let \(M=2pq\). Any stabilizing involution has twist
\(-1\), so Lemma~\ref{lem:general-stabilizer} reduces that case
to \(M=pq\). We may thus assume that the stabilizer is trivial.
The value \(b=pq\) would give a summand of \(XX^*\) of dimension
two containing the unit exactly once by Theorem~\ref{thm:complement}.
The remaining dimension would give a second invertible
constituent of \(XX^*\), contradicting triviality of the stabilizer.
Every remaining proper divisor is at most \(2q\).

By~\eqref{new:eq:dyadic-coefficients} the trace for \(\sqrt{2pq}\)
gives two disjoint expressions for \(\sqrt{pq}\) with the original
positive integer weights. For \(p\ge5\) we obtain
\(r\ge(p+1)(q+1)/2\), hence \(b\ge2p+2q\).
For \(p=3\), if both columns have at least \(q+1\) terms, then
\(b\ge2q+6\). Otherwise one column has \(q\) terms and contributes
\(2q-1\) to \(s\) in~\eqref{eq:smallmass}, including the only
possible unit weight. The other column therefore has at least
\(q+1\) terms by Lemma~\ref{lem:three-q}. Its total weight is at
most \(6q-(2q-1)=4q+1\), so some weight is two or three.
This gives \(b\ge s\ge2q+1\), again a contradiction.
\end{proof}

\section{Four and eight times an odd prime}\label{sec:four-eight}

\begin{theorem}\label{thm:four-eight}
For every odd prime \(p\), a simple object \(X\) with
\(d_X^2=4p\) or \(8p\) generates a weakly group-theoretical
fusion category.
\end{theorem}

Descent bounds the total dimension contributed to \(X^2\) by
simples of dimension at most five. This limits the number of
columns in which a coefficient of modulus two or four can come
from a single term. Counting the remaining terms strengthens
the bound of Lemma~\ref{lem:columns}.

\begin{lemma}\label{lem:four-eight-column}
Fix a prime \(p\ge5\) and suppose
\[
 \sum_{j=1}^n u_j t_j=2\sqrt p
\]
for positive integers \(u_j\) and roots of unity \(t_j\).
Write \(s=\sum_{u_j\le5}u_j\).
\begin{enumerate}
\item If \(s\le4\), then \(n\ge p\).
\item If \(s\le8\), then \(n\ge p-1\). If \(n=p-1\), then
\(s\ge6\) and either some weight equals four or \(p=5\) and all
four weights equal two.
\end{enumerate}
\end{lemma}

\begin{proof}
Use~\eqref{new:eq:prime-column} with \(c=2\) and divide the
coefficients by \(\varepsilon_p\). The distinguished coefficients
are \(z,z+2,z-2\), with multiplicities \(1,(p-1)/2,(p-1)/2\).
Every nonzero coefficient requires at least one term. If its column
contains just one term, the weight of that term equals the modulus
of the coefficient. For \(z\notin\{0,2,-2\}\) all \(p\) coefficients
are nonzero, so \(n\ge p\).

For \(z=0\) the \(p-1\) nonzero coefficients all have modulus
two. At most \(\lfloor s/2\rfloor\) of their columns can be
singletons. Thus
\[
 n\ge 2(p-1)-\lfloor s/2\rfloor.
\]
For \(s\le4\) this gives \(n\ge p\). For \(s\le8\) it gives
\(n\ge p-1\), with equality possible only for \(p=5\) and four
singletons of weight two.

For \(z=\pm2\), one coefficient has modulus two and
\((p-1)/2\) have modulus four. At most one of these columns can
be a singleton if \(s\le4\), and at most two if \(s\le8\).
Counting two terms for each remaining nonzero coefficient gives
\(n\ge p\) or \(n\ge p-1\), respectively. Equality \(n=p-1\)
requires two singletons, at least one of weight four, with total
weight at least six.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:four-eight}]
Theorem~\ref{thm:small-interval} handles \(p=3\). Assume
\(p\ge5\) and consider \(4p\) before \(8p\). Suppose that
\(\E=\gen X\) is not weakly group-theoretical. As in
Section~\ref{sec:complement}, take \(\mathcal H\) to be the
largest weakly group-theoretical subcategory of \(\E\).

The stabilizer \(G[X]\) is trivial. By~\eqref{eq:stabilizer-divides}
the only possible prime orders are \(p\) and two. An element of
order \(p\) would require \(p^2\mid M\) by
Lemma~\ref{lem:general-stabilizer}. An involution reduces \(4p\)
to \(p\) or \(2p\), and \(8p\) to \(2p\) or \(4p\). These cases
follow from Corollary~\ref{new:cor:prime-solvability} and, in the
last instance, the first part of this proof.

In Theorem~\ref{lem:descent} the only possible value of \(k>1\)
is two, since \(k^2\mid M\). This would reduce the claim to
squared dimension \(p\) or \(2p\), so \(k=1\).
By~\eqref{eq:obstruction}, \(M/b\) is one plus a nonempty sum of
integers each divisible by at least two distinct primes.
In particular \(M/b\ge7\), and \(M/b\ne8\) since seven is prime
and two summands would already total at least twelve.
If \(p\mid b\), then \(M/b\) would divide eight, which is
impossible. Thus
\[
 b\le4\quad(M=4p),\qquad b\le8\quad(M=8p).
\]
By Theorems~\ref{thm:small-interval} and~\ref{thm:twentyfive},
each weight \(w_j\le5\) in~\eqref{eq:copytrace} comes from a
simple in \(\mathcal H\). Hence Theorem~\ref{thm:complement} gives
\[
 \sum_{w_j\le5}w_j\le b.
\]
At most one weight equals one by Lemma~\ref{lem:invertible-square}.

For \(M=4p\), Lemma~\ref{lem:four-eight-column} gives \(r\ge p\).
At most two weights can be below six, since three would sum
to at least five. Their combined deficit from six is at most
\((6-1)+(6-2)=9\). Thus
\[
 4p=\sum_j w_j\ge6r-9\ge6p-9,
\]
which is impossible for \(p\ge5\).

For \(M=8p\), compare the two coefficients in~\eqref{new:eq:dyadic-coefficients} after multiplying that identity
by two. This gives two disjoint expressions for \(2\sqrt p\) with
unchanged weights. By Lemma~\ref{lem:four-eight-column}, each
has at least \(p-1\) terms, and equality requires a contribution
of at least six from weights below six. These contributions total
at most eight, so the two expressions cannot both attain equality.
Thus \(r\ge2p-1\). At most four weights are below six, with total
deficit at most \((6-1)+3(6-2)=17\). Hence
\[
 8p\ge 6r-17\ge 12p-23,
\]
which excludes every prime \(p\ge7\).

For \(p=5\) we must have \(r=9\), since ten terms would have
total weight at least \(60-17>40\). The two expressions thus have
four and five terms. Exactly four weights are below six, since
three would give a deficit of at most thirteen, whereas
\(6\cdot9-40=14\). None of these four weights can equal four or
five, since their total is at most eight and at most one equals
one. By Lemma~\ref{lem:four-eight-column} the shorter expression
has four weights equal to two. The other five weights are all at
least six and sum to thirty-two.

Apply the column argument to the longer expression. The cases
\(z=0,\pm2\) would require at least six terms, since no column
of modulus two or four can be a singleton. Thus all five
distinguished columns are singletons. Their moduli \(x=|z|\),
\(y=|z+2|\), \(v=|z-2|\) satisfy
\[
 x+2y+2v=32,\qquad y^2+v^2=2x^2+8.
\]
The first equation with \(x,y,v\ge6\) gives
\((x,y,v)=(8,6,6)\) or \((6,6,7)\) up to interchanging \(y,v\).
Neither satisfies the second equation.
\end{proof}

\section{Squared dimension twenty-seven}\label{sec:twentyseven}

\begin{theorem}\label{thm:twentyseven}
Every simple object \(X\) of dimension \(3\sqrt3\) in a braided
fusion category generates a weakly group-theoretical subcategory.
\end{theorem}

\begin{proof}
Suppose otherwise and apply Theorem~\ref{lem:descent}.
The only possible nontrivial square divisor of \(27\) is nine,
which would reduce the squared dimension to three, contrary to
Theorem~\ref{thm:small-interval}. With \(k=1\), the proper divisors
\(b=3,9\) would require \(27/b-1\) to be a sum of positive
integers each having at least two distinct prime factors.
Neither eight nor two is such a sum, so \(b=1\).
The possible lists of nonunit dimensions in \(A=XX^*\) are
therefore
\begin{equation}\label{eq:twentyseven-lists}
 (26),\quad(6,20),\quad(12,14),\quad(6,6,14),\quad(6,10,10).
\end{equation}

Assign weights and phases to the simple summands of \(X^2\)
as in~\eqref{eq:copytrace}.
If \(X^2\) has an invertible summand \(g\), then
\(X=gX^*\), hence \(X^2=gA\). Otherwise every weight is at
least six, by Theorems~\ref{thm:complement},
\ref{thm:small-interval} and~\ref{thm:twentyfive}, since
\(d_{(X^2)_{\mathcal H}}\le1\).
Thus there are at most four terms in
\[
 \sum_j w_j\lambda_j=3\sqrt3,\qquad \sum_j w_j=27.
\]
Each weight is either one or at least six, and if one occurs then
every other weight is even by~\eqref{eq:twentyseven-lists}.

\emph{The possible phases.}
Put \(\zeta=e^{\pi i/6}\). Remove any vanishing subsums on the
left until none remains. We first show that the surviving phases
lie in \(\mu_{12}\).
Let \(N\) be the least common multiple of twelve and the orders
of the remaining phases. If \(q\mid N/12\) is a prime with
\(q^2\mid N\), group terms by their powers of \(\zeta_N\)
modulo \(q\). The independence of
\(1,\zeta_N,\ldots,\zeta_N^{q-1}\) over
\(\QQ(\zeta_{N/q})\) forces every nonzero residue class to
be empty, since the right side belongs to the base field.
This contradicts minimality of \(N\).
A prime \(q\ge5\) occurring to the first power would instead
give \(q\) equal coefficients of
\(1,\zeta_q,\ldots,\zeta_q^{q-1}\) after moving the right side
to the constant coefficient. Some nonconstant coefficient is
nonzero, since no vanishing subsum remains. Thus \(q=5\) and
each nonconstant coefficient is a singleton of modulus
\(3\sqrt3\), impossible for integral weights.
It follows that \(N=12\). Even powers of \(\zeta\) sum
separately to zero by the decomposition
\(\QQ(\zeta)=\QQ(\zeta^2)\oplus\zeta\QQ(\zeta^2)\).
Hence only the directions \(\pm\zeta,\pm\zeta^{-1},\pm i\)
remain.

Using \(\zeta+\zeta^{-1}=\sqrt3\) and
\(\zeta-\zeta^{-1}=i\), the signed coefficients of
\(\zeta,\zeta^{-1},i\) are
\[
 (3+h,3-h,-h),\qquad h\in\ZZ.
\]
Conjugation allows us to take \(h\ge0\). If any vanishing
subsum had been removed, at most two terms would remain.
Then \(h=0\) or \(3\), and a weight three would be necessary,
a contradiction.

\emph{Cancellation between opposite phases.}
In each direction let the cancelled weight be the smaller of the
two totals at opposite phases. Summing over directions, the total
cancelled weight is
\[
 C=\frac{27-(3+h)-|3-h|-h}{2}.
\]
Thus \(C\) is a nonnegative integer only for
\(h=1,3,5,7,9\). For \(h=1,5\), two of the three nonzero
coefficients have absolute value between two and five. Each of
these two coefficients needs at least two terms, leaving no term
for the third. For \(h=7\), all three coefficients are nonzero
and the one of absolute value four needs two terms. They must
account for all the cancellation, so their weights would be
\(4+C=7\) and \(C=3\), which is impossible. For \(h=9\) we have
\(C=0\) and the unsigned totals are \(12,6,9\).

For \(h=3\), let \(r\) be the total weight at \(+i\).
The weight at \(-i\) is \(r+3\), so \(6\le r\le9\).
Indeed \(r=0,1\) would require a total weight three or four,
and no integer between two and five is a sum of the permitted
weights with at most one unit. The cancelled weight outside the
imaginary axis is \(9-r\le3\). If positive, it can only be
one, coming from a unit weight. This cannot lie in the
\(\pm\zeta^{-1}\) direction, whose signed coefficient is zero,
since that would require two units. In the \(\pm\zeta\)
direction it would require total positive weight seven, contrary
to evenness of all other weights. Thus \(r=9\), with unsigned
totals \(6,0,21\).

\emph{Comparison with \(A\).}
For unsigned totals \(u,v,w\) in the three directions,~\eqref{eq:twentyfive-twists} gives
\(L=u\zeta^{-2}+v\zeta^2-w\). Up to conjugation this equals
\(3i\sqrt3\) or \(-18+3i\sqrt3\). Consequently the nonunit
part \(L-1\) of the twist sum on \(A\) is one of
\[
 D_1=2+6\omega,\qquad D_2=-16+6\omega,
 \qquad \omega=e^{2\pi i/3}.
\]
Their squared moduli are \(28\) and \(388\).
Neither has modulus \(26\). For \((12,14)\) the expression
\((|D_j|^2-12^2-14^2)/(12\cdot14)\) would be a sum of a root
of unity and its inverse, hence an integer since it is rational.
Its two possible values are \(-13/7\) and \(2/7\).

For \((6,20)\) and \((6,10,10)\), reduction modulo five
makes the twist of the six-dimensional summand congruent to
\(2+\omega\) or \(-1+\omega\). Both have modulus \(\sqrt3\)
under all embeddings. The difference from a root of unity has
all conjugates of modulus less than five, so divisibility by
five would force equality, a contradiction.
Finally for \((6,6,14)\), reduction modulo three forces the
twist of the dimension-fourteen summand to be one by the same
norm argument. The two remaining twists would then sum to
\(-2+\omega\) or \(-5+\omega\), both of modulus greater
than two. This exhausts~\eqref{eq:twentyseven-lists}.
\end{proof}

\section{Squared dimension thirty-two}\label{sec:thirtytwo}

Here the two nonzero coefficients of \(4\sqrt2\) in the cyclotomic basis
each require a pair of summands. The weights of these pairs force
the character \(\chi_X\) to vanish on \(A\), which will contradict
the divisibility of its values on the three nonunit constituents.

\begin{theorem}\label{thm:thirtytwo}
A simple object \(X\) of dimension \(4\sqrt2\) in a braided
fusion category generates a weakly group-theoretical subcategory.
\end{theorem}

\begin{proof}
Assume otherwise. In Theorem~\ref{lem:descent}, a nontrivial
square divisor \(k^2\) would give a counterexample of squared
dimension eight or two, contrary to Theorem~\ref{thm:small-interval}.
Thus \(k=1\). The proper divisors \(b\) of \(32\) for which
\(32/b-1\) can be a sum of members of \(\mathcal P\)
are one and two. For \(b=2\), the nonunit summand of
\(A_{\mathcal H}\) is a stabilizing involution. By
Lemma~\ref{lem:general-stabilizer}, it suffices to treat squared
dimension eight or sixteen, both already covered.

Hence \(b=1\), and the possible lists of nonunit dimensions
in \(A=XX^*\) are \((10,21)\) and \((6,10,15)\).
In particular \(\dim\End(X^2)=\dim\End(A)\le4\).
In the notation of~\eqref{eq:copytrace}, there are at most
four terms in
\[
 \sum_j w_j\lambda_j=4(\zeta_8+\zeta_8^{-1}),
 \qquad \zeta_8=e^{\pi i/4}.
\]
Each weight is at least six, apart from at most one unit weight,
by Theorems~\ref{thm:complement}, \ref{thm:small-interval}
and~\ref{thm:twentyfive}. Indeed, the total weight belonging to
\(\mathcal H\) is at most one.

Take a common multiple \(2^a m\) of eight and the orders of
the phases, with \(m\) odd. As in Lemma~\ref{lem:columns}, use
the basis of powers of \(\zeta_{2^a}\) with exponents
\(0,\ldots,2^{a-1}-1\) over \(\QQ(\zeta_m)\), replacing the
basis element \(\zeta_8^3\) by its negative \(\zeta_8^{-1}\).
Each phase contributes a root of unity to a single basis
coefficient. The coefficients of \(\zeta_8\) and
\(\zeta_8^{-1}\) must each be four. As no weight equals four,
each coefficient requires two terms, exhausting the four available.
Thus \(\dim\End(A)=4\), so
\[
 A=\one+P+Q+V,\qquad d_P=6,\quad d_Q=10,\quad d_V=15.
\]

In either coefficient write \(r\xi+s\eta=4\) with \(r\le s\).
A unit weight is impossible since \(s-1\ge5\), so \(r,s\ge6\).
The rational algebraic integer
\[
 \xi/\eta+\eta/\xi=\frac{16-r^2-s^2}{rs}
\]
is strictly less than \(-1\), since
\(r^2+s^2-rs\ge rs\ge36\). Hence the two phases are
opposite, \(s-r=4\), and the phase at the larger weight is one.
The two pairs have total weight \(32\), so both are \((6,10)\).
Consequently
\[
 S_{XX}=\theta_X^2\sum_j w_j\lambda_j^2
        =16\theta_X^2(\zeta_8^2+\zeta_8^{-2})=0,
 \qquad \chi_X(A)=|\chi_X(X)|^2=0.
\]

For a simple \(Y\), both \(\chi_X(Y)=S_{XY}/d_X\) and
\(d_X\chi_X(Y)/d_Y=\chi_Y(X)\) are algebraic integers. Every
conjugate of \(\chi_X(Y)\) is an eigenvalue of the integral
fusion matrix of \(Y\) and hence has modulus at most \(d_Y\).
Equality for the original embedding forces scalar monodromy of
\(X,Y\) by equality in the triangle inequality. Such a \(Y\)
centralizes \(XX^*\) by~\cite[Proposition~3.22]{DGNO}.
For \(Y=P,Q,V\) this is impossible, since then \(Y\) belongs
to the symmetric center of \(\D\) and thus to \(\mathcal H\).

The dimension \(d_X=4\sqrt2\) is invertible modulo every odd
integer, since \(d_X^2=32\). Therefore
\[
 \chi_X(P)=3u,\qquad \chi_X(Q)=5v,\qquad \chi_X(V)=15w
\]
for algebraic integers \(u,v,w\). Every conjugate of \(w\)
has modulus at most one, and the original value has modulus
strictly less than one. Its algebraic norm gives \(w=0\).
Now \(\chi_X(A)=0\) implies
\[
 3u+5v=-1,\qquad \frac{v-1}{3}=-\frac{u+2}{5}.
\]
The common value is an algebraic integer by coprimality of three
and five. All its conjugates have modulus at most \(4/5\), since
all conjugates of \(u\) have modulus at most two. Thus \(v=1\)
and \(u=-2\), contradicting \(|\chi_X(P)|<6\).
\end{proof}

\section{Three odd prime factors greater than three}\label{sec:triple-large}

\begin{theorem}\label{thm:triple-large}
Let \(5\le p<q<r\) be primes. Every simple object of squared
dimension \(pqr\) or \(2pqr\) generates a weakly group-theoretical
fusion category.
\end{theorem}

The argument for two primes counted nonzero entries of a coefficient
array. With three primes we keep the individual terms in each entry
and increase the cost of each term of weight at most five.
Descent bounds the resulting sum from above. Mixed differences of
the array give a conflicting lower bound.

\begin{proof}
\emph{An upper bound from descent.}
Let \(M=d_X^2\) and suppose that \(\gen X\) is not weakly
group-theoretical. By square-freeness, \(k=1\) in
Theorem~\ref{lem:descent}. Set
\[
 (h,\alpha)=
 \begin{cases}
  (p,1)&p\ge7,\\
  (q,3/2)&p=5.
 \end{cases}
\]
Then \(M/b\ge h\). Indeed, when \(p\ge7\) the only possible
divisors of \(M\) below \(p\) are one and two. When \(p=5\) every
divisor below \(q\) belongs to \(\{1,2,5,10\}\). None of these
values is admissible in~\eqref{eq:obstruction}, by
Remark~\ref{rem:no-divisor}.

Give a term of positive integer weight \(w\) the cost
\[
 c(w)=w+\alpha w\,\boldsymbol{1}_{\{w\le5\}}.
\]
Every simple of integral dimension at most five belongs to
\(\mathcal H\) by Theorems~\ref{thm:small-interval}
and~\ref{thm:twentyfive}. Theorem~\ref{thm:complement} therefore
bounds the cost of the trace~\eqref{eq:copytrace} by
\(M+\alpha b\le M(1+\alpha/h)\).
For \(M=2pqr\), comparing the coefficients in~\eqref{new:eq:dyadic-coefficients} gives two disjoint expressions
for \(\sqrt{pqr}\) with the original weights. Thus in either case
it suffices to prove that every expression for \(\sqrt{pqr}\)
as a sum of positive integer multiples of roots of unity has cost
strictly greater than \(pqr(1+\alpha/h)\).

\emph{The coefficient array.}
Put \((p_1,p_2,p_3)=(p,q,r)\), \(k_i=(p_i-1)/2\),
\((x,y,z)=(1/k_1,1/k_2,1/k_3)\) and \(S=x+y+z\).
Choose a common conductor \(m\prod_i p_i^{a_i}\) with
\((m,pqr)=1\), \(4\mid m\) and \(a_i\ge1\).
As in Lemma~\ref{lem:pq-support}, take the coefficient of
one over \(\QQ(\zeta_m,\zeta_p,\zeta_q,\zeta_r)\) and divide by
\(\prod_i\varepsilon_{p_i}\). This can discard terms and
multiplies the remaining phases by a root of unity. Collect
coefficients at triples of exponents of \(\zeta_p,\zeta_q,\zeta_r\),
retaining the terms and their individual costs in each cell.

The array of coefficients differs from
\[
 (i,j,l)\longmapsto \chi_p(i)\chi_q(j)\chi_r(l)
\]
by a sum of arrays each independent of at least one index.
Indeed, over \(\QQ(\zeta_m)\) the evaluation map is the tensor
product of three maps sending basis vectors to the respective
powers of \(\zeta_{p_i}\), followed by multiplication.
Each of the three kernels is the line of constant vectors.
Multiplication on the tensor product of the images is injective
by the cyclotomic degree formula. Passing to the three quotients
by the constant vectors therefore gives the claimed kernel.

In each coordinate choose one representative of each character
value \(+1,-1,0\), independently and uniformly from the corresponding
classes. In the selected \(3\times3\times3\) array call the eight
cells with no zero coordinate the sign cells. Let \(C\) be their
total cost and \(C_i\) the total cost in the four cells with a
zero in position \(i\) and signs in the other two positions.
Consider the weighted sum
\[
 C+\sum_{i=1}^3 C_i/k_i.
\]
A given sign cell is selected with probability \(1/(k_1k_2k_3)\),
and a cell with a single zero in position \(i\) with probability
\(k_i/(k_1k_2k_3)\). The expected weighted sum is therefore at most
the original cost divided by \(k_1k_2k_3\).

\emph{Mixed differences.}
Multiply each term in a sign cell by the product of its three
signs. The sum of the signed terms is eight, since differencing
in all three coordinates kills every array independent of one
index. Let \(S_i\) be the sum of the signed terms with a plus in
position \(i\). In the four cells with zero in that position, the
mixed difference with respect to the other two signs is \(S_i-4\).
Indeed, differencing between plus and zero in position \(i\) and
between plus and minus in the other two positions gives
\((1-0)(1-(-1))^2=4\).

Call a term large if its weight is at least six. If no term in
the sign cells is large, then \(C\ge8(1+\alpha)\) by the triangle
inequality. If at least two are large, we claim
\[
 C\ge14\quad(\alpha=1),\qquad C\ge16\quad(\alpha=3/2).
\]
First suppose there are only two terms, of weights \(u,v\ge6\)
with \(u+v<16\). If their sum has modulus eight, then
\[
 \frac{64-u^2-v^2}{uv}
\]
is a rational algebraic integer, being a root of unity plus its
inverse. It lies strictly between \(-2\) and zero, since
\(|u-v|<8\) and \(u^2+v^2>64\). Hence \(u^2-uv+v^2=64\).
Modulo two, this quadratic form vanishes only when both variables
are even. Dividing by four and repeating twice shows that
\(8\mid u\) and \(8\mid v\), contrary to \(u+v<16\).

A third term brings the cost to at least fourteen for \(\alpha=1\).
For \(\alpha=3/2\), the only additional lists of cost below
sixteen are \((6,6,1)\) and \((6,7,1)\).
Reducing the signed sum modulo six in the algebraic integers makes
\(2-t\) or \(2-t-t'\), respectively, divisible by six, for roots
of unity \(t,t'\). All conjugates of the difference have modulus
less than six, so its quotient by six has norm of modulus less
than one and must vanish.
The first equality is impossible. The second forces both the
weight-seven and the weight-one phases to equal one, leaving
the weight-six term with zero contribution, also impossible.

\emph{One large term.}
Suppose exactly one term in the sign cells is large. Let \(d\)
be the total weight of the other terms in these cells. Then
\[
 C\ge\max(6,8-d)+(1+\alpha)d,\qquad
 4-d\le |S_i-4|\le4+d.
\]
Indeed, the large term has weight at least \(8-d\). Of the two
sums \(S_i\) and \(8-S_i\), the one omitting that term has
modulus at most \(d\). Both are equidistant from four.

Since the terms counted by \(C_i\) give a signed sum of modulus
\(|S_i-4|\), we obtain
\[
\begin{array}{@{}ccccc@{}}
 \toprule
 d&0&1&2&3\\
 \midrule
 \text{lower bound for } C_i&8&3(1+\alpha)&2(1+\alpha)&1+\alpha\\
 \bottomrule
\end{array}
\]
If those cells have no large term, the triangle inequality gives
\(C_i\ge(4-d)(1+\alpha)\). If they contain a large term,
\(C_i\ge6\) suffices for \(d=2,3\). For \(d=0,1\) the upper
bound \(4+d\) on the modulus requires other terms of total weight
at least \(2-d\), which gives the stated bounds. For \(d\ge4\)
we have \(C\ge6+4(1+\alpha)\).

\emph{Comparison of bounds.}
Combining the cases gives
\[
 C+\sum_{i=1}^3 C_i/k_i\ge
 \begin{cases}
 \min\{8+8S,10+4S\}&p\ge7,\\
 \min\{8+8S,16\}&p=5.
 \end{cases}
\]
For \(p\ge7\) we have \(S\le7/10\). The bounds for \(d=0,2\)
are the two entries of the first minimum. Their mean \(9+6S\)
is the bound for \(d=1\), and \(12+2S\) for \(d=3\) exceeds
\(10+4S\). For \(p=5\) we have \(S\le31/30\). The bound for
\(d=1\) is \((19+15S)/2\ge8+8S\). The bounds \(11+5S\) and
\((27+5S)/2\) for \(d=2,3\) are convex combinations of \(8+8S\)
and \(16\).

It remains to compare these minima with
\(pqr(1+\alpha/h)/(k_1k_2k_3)\).
For \(p\ge7\) this target is \(T=8(1+x)(1+y/2)(1+z/2)\).
Using \((x,y,z)\le(1/3,1/5,1/6)\) coordinatewise, we find
\[
\begin{aligned}
 8+8S-T&=4(1-x)(y+z)-2(1+x)yz>0,\\
 10+4S-T&=2-4x-4x(y+z)-2(1+x)yz\ge4/45.
\end{aligned}
\]
For \(p=5\), the target is
\(T=10(1+5y/4)(1+z/2)\le187/12<16\), since
\(y\le1/3\) and \(z\le1/5\). Also
\[
 8+8S-T=2-9y/2+(3-25y/4)z>0.
\]
Taking expectations proves the required strict lower bound on
the cost.
\end{proof}

\section{Three odd prime factors including three}\label{sec:triple-three}

For squared dimensions \(3qr\) and \(6qr\) we keep \(\sqrt3\) in
the coefficient field and take mixed differences only at \(q\)
and \(r\). The resulting sum is \(4\sqrt3\). If its cost is below
twenty, every subsum stays at least two units from the midpoint
\(2\sqrt3\). This forces a further contribution from the cells
with one zero coordinate.

\begin{lemma}\label{lem:triple-three-cost}
Give a positive integer weight \(w\) the cost \(c(w)=3w\) for
\(w\le5\) and \(c(w)=w\) for \(w\ge6\). Consider sums of positive
integer multiples of roots of unity with at most one term of
weight one.
\begin{enumerate}
\item Every expression for \(2\sqrt3\) has cost at least twelve.
\item Every expression for \(4\sqrt3\) has cost at least eighteen.
If the cost is below twenty, every subsum \(U\), including the
empty sum, satisfies \(|U-2\sqrt3|\ge2\).
\end{enumerate}
\end{lemma}

\begin{proof}
Every term other than the possible unit term costs at least six.
For (i) a single term is impossible because its modulus is an
integer. A pair of cost below twelve would have weights one and
either two or an integer at least six. The sum would have modulus
at most three or at least five, respectively. Three terms already
cost at least fifteen.

For (ii) suppose the cost is less than twenty. There are at most
three terms, since four cost at least twenty-one. Multiply by
\(i\) and set \(\omega=\zeta_3\), so that the target is
\(4(\omega-\omega^2)\). Group the terms by their \(3\)-primary
exponents as in~\eqref{new:eq:prime-column}. The coefficients
at \(1,\omega,\omega^2\) are \(z,z+4,z-4\), respectively.
At least two of these are nonzero. The terms outside these
columns sum to zero by the basis argument of Lemma~\ref{lem:pq-support},
so there can be none.

If a coefficient vanishes, the two nonzero moduli are four and
either four or eight. With two terms the cost is at least twenty.
With three terms one column is a singleton. A singleton of
weight four costs twelve, leaving less than the minimum cost
nine for the other two terms. For a singleton of weight eight
the remaining pair must have modulus four with cost below twelve.
As in (i), such a pair has modulus at most three or at least five.

Thus all three columns are singletons. Their coefficients have
integral moduli and phases of order prime to three. The relation
\(|z+4|^2-|z|^2=16+8\operatorname{Re}z\) shows that the three
real parts are rational. A root of unity of order prime to three
with rational real part has real part zero or \(\pm1\).
Indeed, twice its real part is an integer, and real part
\(\pm1/2\) would require order three or six. At least one
coefficient has nonzero real part and hence is an integer.
It follows that \(z\in\ZZ\). Conjugating and negating the
expression preserves the target and replaces \(z\) by \(-z\),
so we may take \(z>0\).

The cost \(c(z)+c(z+4)+c(|z-4|)\) is below twenty only for
\(z=2,3\). Indeed \(z=1,5,6\) give costs \(27,27,22\),
respectively, \(z=4\) was excluded, and \(z\ge7\) gives total
weight at least twenty-one. The two possible lists after the
normalization are
\[
 (2,6\omega,-2\omega^2),\qquad (3,7\omega,-\omega^2),
\]
of costs eighteen and nineteen. Complementary subsums are
equidistant from \(2(\omega-\omega^2)\). For the three singletons
the squared distances from this midpoint are \(16,12,4\) and
\(21,19,7\), respectively. The empty sum has squared distance
twelve. Undoing the normalization preserves these distances.
\end{proof}

\begin{theorem}\label{thm:triple-three}
Let \(5\le q<r\) be primes. Every simple object of squared
dimension \(3qr\) or \(6qr\) generates a weakly group-theoretical
fusion category.
\end{theorem}

\begin{proof}
Let \(M=d_X^2\) be one of the indicated integers, treating
\(3qr\) first. Square-freeness and
Lemma~\ref{lem:general-stabilizer} exclude every odd prime from
the order of the stabilizer. For \(3qr\) this gives a trivial
stabilizer by~\eqref{eq:stabilizer-divides}. For \(6qr\)
a stabilizing involution would have twist \(-1\) and reduce
the claim to \(3qr\) by the same lemma. Thus in a counterexample
\(G[X]\) is trivial and at most one weight in~\eqref{eq:copytrace}
equals one by Lemma~\ref{lem:invertible-square}.

By Theorem~\ref{lem:descent} we have \(k=1\) and \(b\le M/7\).
The terms of weight at most five have total weight at most \(b\)
by Theorems~\ref{thm:small-interval}, \ref{thm:twentyfive}
and~\ref{thm:complement}. Thus the trace costs at most
\(M+2b\le9M/7\) in the sense of Lemma~\ref{lem:triple-three-cost}.
It suffices to show that every expression for \(\sqrt{3qr}\) of
the kind considered in that lemma costs strictly more than
\(27qr/7\). For \(6qr\) this estimate applies separately to the
two disjoint expressions obtained from~\eqref{new:eq:dyadic-coefficients}.

Apply the coefficient calculation of Lemma~\ref{lem:pq-support}
at \(q,r\), keeping \(\sqrt3\) in the base field by choosing
\(12\) to divide the part of the conductor prime to \(qr\).
After division by \(\varepsilon_q\varepsilon_r\) the coefficients are
\[
 c_{ij}=\sqrt3\,\chi_q(i)\chi_r(j)+u_i+v_j.
\]
Retain the terms and their individual costs in each cell.
Put \(l=(q-1)/2\), \(m=(r-1)/2\), \(y=1/l\) and \(z=1/m\).
Choose representatives for the three character values along
each axis as in Lemma~\ref{lem:pq-support}. In the selected
\(3\times3\) array count the costs in the four sign cells with
weight one, those in \((0,\pm)\) with weight \(y\), and those
in \((\pm,0)\) with weight \(z\). Ignore the origin.
By the selection probabilities the expected weighted cost is at
most the original cost divided by \(lm\).

Multiply the terms in each sign cell by the product of the signs.
Their sum is \(4\sqrt3\). Let \(C\) be their total cost.
In the notation of the selected rows and columns, put
\[
 U=c_{+,+}-c_{+,-},\qquad V=c_{+,+}-c_{-,+}.
\]
Both are subsums of the signed terms. The differences
\[
 c_{0,+}-c_{0,-}=U-2\sqrt3,\qquad
 c_{+,0}-c_{-,0}=V-2\sqrt3
\]
therefore control the cost in the other four cells.

If \(C<20\), then Lemma~\ref{lem:triple-three-cost} gives
\(C\ge18\) and both differences have modulus at least two.
Each difference costs at least six. If either difference
vanishes, the signed terms split into two expressions for
\(2\sqrt3\), so \(C\ge24\). In the remaining case, \(C\ge20\)
and both differences are nonzero. Each costs at least three,
and at least one costs at least six, since the weight one occurs
at most once. As \(y\ge z\), the weighted cost in all cases is
at least
\[
 \min\{18+6y+6z,\ 24,\ 20+3y+6z\}.
\]
Each entry exceeds the target
\[
 \frac{27qr}{7lm}=\frac{108}{7}(1+y/2)(1+z/2).
\]
Indeed, subtracting the target from each entry gives a function
decreasing in both variables. At the largest possible values
\(y=1/2\) and \(z=1/3\), the three entries are \(23,24,47/2\)
and the target is \(45/2\). Taking expectations gives the desired inequality.
\end{proof}

\section{Generators of dimension six}\label{sec:six}

\begin{theorem}\label{thm:six}
Every simple object of Frobenius--Perron dimension six in a
complex braided fusion category generates a weakly group-theoretical
fusion subcategory.
\end{theorem}

Two candidate spectra on \(X^2\) give the same ribbon trace
and twist sum. One leads to incompatible
multiplicities on three and four strands. For the other, the
three-strand action forces a projection to be linear over \(XX^*\).
We establish the four-strand bound first, since it also rules out
a case in which \(X^2\) contains an invertible object.

Fix a counterexample \(X\). By Lemma~\ref{lem:integer} applied
to tensor words, \(\E=\gen X\) is integral. Set \(A=XX^*\)
and \(\D=\gen A\), and let \(\mathcal H\) be the largest weakly
group-theoretical subcategory of \(\E\).
No proper divisor of \(36\) belongs to the set \(\mathcal N\)
of Remark~\ref{rem:no-divisor}. By Theorem~\ref{lem:descent},
\(k=b=1\), so \(A_{\mathcal H}=\one\) and the dimensions of the
nonunit constituents of \(A\) partition \(35\) into members
of \(\mathcal P\). The proof of Theorem~\ref{thm:twentyfive}
gives the five possible partitions
\[
 (35),\quad (15,20),\quad (14,21),\quad (6,14,15),\quad (10,10,15).
\]
The first gives \(\dim\End(X^2)=\dim\End(A)=2\), contrary to
Lemma~\ref{lem:nine-two-eigenvalues}. For the other four we
compare the twists in \(A\) with the eigenvalues of the
normalized braiding \(R_X=\theta_X^{-1}c_{X,X}\).
In the notation of~\eqref{eq:copytrace} and~\eqref{eq:twentyfive-twists},
\[
 \begin{gathered}
 \sum_jw_j\lambda_j=6,\qquad \chi_X(X)=\theta_X^2\overline L/6,\\
 L=\sum_{V\in\Irr(\D)}\pair V A d_V\theta_V=\sum_j w_j\lambda_j^{-2}.
 \end{gathered}
\]
All congruences are in the ring of algebraic integers.
Write \(\omega=\exp(2\pi i/3)\).

Two spectra will require braid representations on more than
two strands. Let \(C,D\) be the adjacent normalized braid
generators on \(X^3\). The normalized full twist \(Z=(CD)^3\)
acts on \(\Hom(U,X^3)\) by \(\theta_U\theta_X^{-9}\) for simple
\(U\). Suppose the \(\lambda\)-eigenspace of \(R_X\) is a simple
object \(V\), and denote the corresponding projection onto
\(VX\) in \(X^3\) by \(E_\lambda\). Balancing gives
\begin{equation}\label{eq:negative-characters}
 \frac{\chi_X(V)}{\theta_X^4}
   =\frac{\lambda^{-2}}6\Tr(E_\lambda Z).
\end{equation}
Indeed, \(\theta_V=\theta_X^4\lambda^2\), and the monodromy
of \(V\) with \(X\) on the \(U\)-summand of \(VX\) is
\(\theta_U/(\theta_V\theta_X)\). Taking the trace gives~\eqref{eq:negative-characters}. Accordingly, in any calculation
on \(X^3\) we weight the ordinary multiplicity of each irreducible factor
in \(\Hom(U,X^3)\) by \(d_U\) and sum over simple \(U\).

\subsection{The cubic spectrum on three strands}\label{sec:cubic-six}

The same three-strand calculation applies whether or not
\(X^2\) contains an invertible summand. Consider the group
\[
 \Gamma=\langle a,b\mid a^3=b^3=1,\ aba=bab\rangle.
\]
For \(i\in\ZZ/3\ZZ\), let \(L_i\) send both generators to
\(\omega^i\).

\begin{proposition}\label{prop:cubic-six}
Suppose \(R_X\) has eigenvalues \(1,\omega,\omega^2\) of
spectral dimensions \(16,10,10\), respectively, and its
\(\omega\)-eigenspace is simple. Then \(a\mapsto C,\ b\mapsto D\)
defines an action of \(\Gamma\) on \(X^3\) in which \(L_1,L_2\)
are absent and the unique three-dimensional irreducible has
weighted multiplicity fifteen.
\end{proposition}

\begin{proof}
The action factors through \(\Gamma\) since \(R_X^3=\id\).
To bound the order of \(\Gamma\), put
\(x=ba^{-1}\), \(y=axa^{-1}\) and \(z=a^2xa^{-2}\). The braid relation
gives \(y=xz\), and conjugating gives \(z=yx\) and \(x=zy\).
Thus \(y=xyx\) and \(x=yxy\), so conjugation by either of \(x,y\)
inverts the other. Their commutator gives \(x^2=y^{-2}\),
which is central in their subgroup, and conjugation by \(y\)
then gives \(x^4=1\). Hence \(\gen{x,y}\) has at most eight elements,
represented by \(x^i y^j\) with \(0\le i<4\), \(0\le j<2\).
It is normalized by \(a\) and \(b=xa\), so \(|\Gamma|\le24\).

A two-dimensional representation \(M_0\) is given by
\[
 a\longmapsto
 \begin{pmatrix}\omega&1\\0&\omega^2\end{pmatrix},
 \qquad b\longmapsto
 \begin{pmatrix}\omega^2&0\\-1&\omega\end{pmatrix}.
\]
The relations follow by multiplication. This representation is
irreducible, since a sum of characters would have equal generator
matrices. Set \(M_i=L_i\otimes M_0\) and \(W=\operatorname{Sym}^2 M_0\).
The matrices of \(x,y,z\) on \(M_0\) have trace zero and determinant
one, hence square to \(-I\). On \(W\) they are commuting involutions
of trace \(-1\) forming, with the identity, a Klein four group.
Its three nontrivial characters occur once each and \(a\) cycles
their lines, proving irreducibility of \(W\). These seven
inequivalent irreducibles have squared dimensions summing to \(24\),
so they exhaust the list. The matrices give
\[
\begin{array}{@{}ccccc@{}}
 \toprule
 &\operatorname{Spec}(a)&\Tr(ab)&\Tr(ab^{-1})&(ab)^3\\
 \midrule
 L_i&\{\omega^i\}&\omega^{-i}&1&1\\
 M_i&\{\omega^{i+1},\omega^{i+2}\}&\omega^{-i}&0&-I\\
 W&\{1,\omega,\omega^2\}&0&-1&I\\
 \bottomrule
\end{array}
\]

Denote the weighted multiplicities of \(L_i,M_i,W\) by
\(\ell_i,m_i,w\), respectively. The spectral dimensions of \(C\)
are \(96,60,60\), and
\[
 \Tr(CD)=\Tr(CD^{-1})=6.
\]
Indeed, either normalized crossing on \(X^2\), positive or negative,
has trace \(16+10(\omega+\omega^2)=6\). Its partial trace over
either strand is the identity by simplicity. Closing the two
outer strands gives the displayed traces. The table now gives
\begin{align*}
 \ell_i+\sum_{j\ne i}m_j+w&=(96,60,60)_i,\\
 \sum_i(\ell_i+m_i)\omega^{-i}&=6,\qquad \sum_i\ell_i-w=6.
\end{align*}
Separating the coefficients of \(1,\omega\) and setting
\(h=\ell_1+5\) gives
\[
 \begin{aligned}
  (\ell_0,\ell_1,\ell_2)&=(16+h,h-5,h-5),\\
  (m_0,m_1,m_2)&=(25-2h,40-2h,40-2h),\qquad w=3h.
 \end{aligned}
\]
Nonnegativity implies \(5\le h\le12\).

For the simple \(\omega\)-eigenspace \(V\) of \(R_X\), symmetry
of \(S\) gives \(6\chi_X(V)=10\chi_V(X)\), so
\(5\mid\chi_X(V)\). By~\eqref{eq:negative-characters} and the
last column of the table,
\[
 30\mid\Tr(E_\omega Z)=60-2(m_0+m_2)=8h-70.
\]
This forces \(h=5\), hence \(\ell_1=\ell_2=0\) and \(w=15\).
\end{proof}

\subsection{The cubic spectrum on four strands}

\begin{proposition}\label{prop:six-positive}
The normalized braiding \(R_X\) cannot have eigenvalues
\(1,\omega,\omega^2\) of spectral dimensions \(16,10,10\)
with simple \(\omega\)-eigenspace.
\end{proposition}

\begin{proof}
Suppose this spectrum occurs. We compare the three-strand
multiplicities in Proposition~\ref{prop:cubic-six} with a joint
eigenspace of two disjoint crossings on \(X^4\).
Let \(\Gamma_4\) be the quotient of \(B_4\) obtained by imposing
\(a^3=b^3=c^3=1\) on its usual generators. The first two generate a copy
of \(\Gamma\) on the first three strands, since the map
\(c\mapsto a\) fixing \(a,b\) is a retraction. For any
finite-dimensional complex representation \(H\) of \(\Gamma_4\)
whose restriction to \(\Gamma\) contains neither \(L_1\) nor
\(L_2\), we claim
\begin{equation}\label{eq:four-strand-bound}
 \dim H_{a=\omega,c=\omega^2}
 \le \dim\Hom_{\Gamma}(W,H).
\end{equation}

\emph{The normal subgroup.}
Put \(x=ca^{-1}\), \(y=bxb^{-1}\), and let
\(\alpha,\beta\) denote conjugation by \(a,b\). We have
\[
 \alpha(x)=x,\quad \beta(x)=y,\quad
 \alpha(y)=x^{-1}y,\quad \beta(y)=yx^{-1}y.
\]
The third equality follows from \(bcb=cbc\) after substituting
\(c=xa\) and using \(bab=aba\). For the fourth, apply
\(\alpha\beta\alpha=\beta\alpha\beta\) to \(x\).
Thus \(N=\gen{x,y}\) is normal and
\[
 x^3=y^3=(x^{-1}y)^3=(xy)^3=1
\]
by applying \(\alpha\) successively to \(y\). For
\(u=yx^{-1}, v=xux^{-1}, w=xvx^{-1}\) we have
\(uvw=uwv=1\) by expanding \(y^3\) and \((yx)^3\).
Thus \(v,w\) commute and \(u=(vw)^{-1}\) commutes with both.
Since \(u\) is conjugate to \(x^{-1}y\), all three have order dividing three.
This gives \(|N|\le27\), as \(N=\gen{u,v,x}\).
The commutator \(z=xyx^{-1}y^{-1}=vu^{-1}\) has order
dividing three and is fixed by \(x\) since \(wv^{-1}=vu^{-1}\).
It is fixed by \(y\) as well. The formulas for \(\alpha,\beta\)
now show that both preserve \(z\). In particular \(z\) is
central, and \(\Gamma_4=N\rtimes\Gamma\) is finite by the
retraction. By semisimplicity it suffices to prove~\eqref{eq:four-strand-bound} for irreducible \(H\).

\emph{Trivial central character.}
If \(z=1\) on \(H\), the operators \(x,y\) commute.
If both act trivially then \(c=a\) and the claim follows.
Otherwise the nonzero pairs of exponents of their joint characters
form a single orbit of size eight. Indeed, on the labels for
\(x,y\) the two conjugations act, up to passing to the inverse
matrices, as
\[
 (i,j)\mapsto(i,j-i),\qquad
 (i,j)\mapsto(j,2j-i)
 \quad\text{over }\mathbb F_3.
\]
These maps are transitive off the origin, as is seen by varying
\(j\) at \(i\ne0\) and then varying the first coordinate.
The stabilizer in \(\Gamma\) of \((0,1)\) is \(\gen a\)
since it contains \(a\) and has order \(24/8=3\).
Choose an \(a\)-eigenline in this weight space. Its eight
translates lie in distinct weight spaces and span a nonzero
\(\Gamma_4\)-submodule, hence all of \(H\). Thus the restriction
to \(\Gamma\) is induced from a character of \(\gen a\).
By Frobenius reciprocity, the absence of \(L_1,L_2\) forces
this character to be trivial. The restriction therefore
contains \(W\) once, since \(\dim W^{\gen a}=1\).
On the three lines with \(x=\omega\), the operator \(a\)
acts by a three-cycle with \(a^3=1\). Its \(\omega\)-eigenline
is exactly the joint eigenspace in~\eqref{eq:four-strand-bound},
since \(c=xa\).

\emph{Nontrivial central character.}
Write \(z=q=\omega^j\), \(j=1,2\), on \(H\).
An explicit three-dimensional representation \(U_j\) of
\(\Gamma_4\), with this central character, is given in a basis
indexed by \(r\in\mathbb F_3\) by
\[
 a_{rr}=q^{r^2},\qquad c_{rr}=q^{(r-1)^2},\qquad
 b_{rs}=\frac{1+2q}{3}q^{-(r-s)^2},
\]
with \(a,c\) diagonal. The matrix \(b\) is Fourier conjugate
to \(a\), since
\(\sum_t q^{t^2+(r-s)t}=(1+2q)q^{-(r-s)^2}\).
Writing \(\gamma=(1+2q)/3\), both \(aba\) and \(bab\) have
entries \(\gamma q^{2rs}\), by completing the square.
Translation gives the second braid relation. The matrix \(x\)
is diagonal with entries \(q^{1+r}\), and \(y=bxb^{-1}\)
sends the line at \(r\) to that at \(r+1\), by summing the
three powers of \(q\). Hence \(xy=qyx\). This restriction to
\(N\) is irreducible and is the unique irreducible for this
central character. Indeed, in any such irreducible one may
start with an \(x\)-eigenvector and use \(y\) to obtain a
vector \(v\) fixed by \(x\). The vectors \(v,yv,y^2v\) have
distinct \(x\)-eigenvalues and span an invariant subspace since
\(y^3=1\). They thus give a basis determining both matrices.

It follows that \(H=U_j\otimes V\) with \(V\) inflated from an
irreducible of \(\Gamma\). To see this, evaluation identifies
\(U_j\otimes\Hom_N(U_j,H)\) with \(H\), and the conjugation
action on the second factor is trivial on \(N\).
The restriction of \(U_j\) to \(\Gamma\) is \(L_j+M_{-j}\).
The line of odd functions has character \(L_j\), and the
remaining two-dimensional space is irreducible since \(a\ne b\)
on \(U_j\). Its spectrum determines its label.
The absence of \(L_1,L_2\) restricts \(V\) to
\[
 L_{-j},\qquad M_j,\qquad W.
\]
Indeed, a one-dimensional choice is forced by \(L_j\).
For a two-dimensional choice use
\(M_{-j}\otimes M_i=L_{i-j}+W\), by the alternating and
symmetric squares of \(M_0\) and uniqueness of \(W\).
For the joint eigenvalues of \(a,c\) on \(U_j\) the exponent
pairs are \((0,j),(j,0),(j,j)\). On tensoring with \(V\)
one adds the same exponent of \(a\) on \(V\) to both coordinates,
since \(c=a\) on \(V\). Neither \(L_{-j}\) nor \(M_j\) gives
the pair \((1,2)\). For \(V=W\) that pair occurs exactly once,
and the restriction contains \(L_j\otimes W\cong W\).
This proves~\eqref{eq:four-strand-bound}.

Apply the inequality to \(\Hom(U,X^4)\) for each simple \(U\),
using the normalized generators, and sum with weights \(d_U\).
Each summand \(Y\) of \(X^3\) contributes \(YX\) of dimension
\(6d_Y\) on restriction to the first three strands. Thus every
weighted multiplicity is multiplied by six. By
Proposition~\ref{prop:cubic-six}, the two forbidden characters
remain absent and the right side is \(6\cdot15=90\).
The left side is \(10\cdot10=100\), since the first and last
crossings act on disjoint pairs. This contradiction proves the
proposition.
\end{proof}

\subsection{An invertible constituent of the square}

\begin{proposition}\label{prop:six-invertible}
If \(X\) is a counterexample to Theorem~\ref{thm:six},
then \(X^2\) has no invertible constituent. In particular,
every self-dual simple object of dimension six generates a
weakly group-theoretical category.
\end{proposition}
\begin{proof}
Suppose that \(g\subset X^2\) is invertible.
Lemma~\ref{lem:invertible-square} gives \(X^2=gA\).
Let \(a\) be the normalized eigenvalue on \(g\). Since \(g\)
centralizes \(\D\), balancing gives, on every copy of \(gV\),
\[
 \lambda^2=a^2\theta_V,\qquad a^2=\theta_g\theta_X^{-4}.
\]
For \((15,20)\), reduction of the trace modulo five followed
by the norm bound gives \(a=1\). For \((14,21)\), reduction
modulo seven gives \(a=-1\). In each case the remaining terms
sum to the difference of their weights, so equality in the
reverse triangle inequality forces both phases to be signs.

For \((6,14,15)\), the trace equation \(a+6x+14y+15z=6\)
gives \(x=1,\ y=-z=a\) by the calculation in the proof of
Theorem~\ref{thm:twentyfive}. Since
\(\theta_V=\lambda^2/a^2\), the two expressions for \(L\)
give \(a^{-2}(6+30a^2)=6+30a^{-2}\), hence \(a^2=1\).
In all three cases we contradict Lemma~\ref{lem:nine-two-eigenvalues}.

For \((10,10,15)\), reduction modulo five again gives \(a=1\).
Write the remaining equation as \(2x+2y+3z=1\).
Then \((z-1)/2\) is integral and its conjugates have modulus
at most one, giving \(z=\pm1\). If \(z=-1\), then \(x=y=1\),
which again gives at most two eigenvalues. If \(z=1\), then
\(\{x,y\}=\{\omega,\omega^2\}\). Their squares are different,
so the two ten-dimensional constituents must be distinct by
balancing. The spectral dimensions at \(1,\omega,\omega^2\)
are then \(16,10,10\), and the \(\omega\)-eigenspace is simple.
Proposition~\ref{prop:six-positive} rules this out. The self-dual
case follows since \(X^2\) then contains \(\one\).
\end{proof}

The list \((6,14,15)\) can now be discarded even when \(X^2\)
has no invertible summand. Its six-dimensional constituent is
self-dual by uniqueness in \(A=A^*\), so belongs to \(\mathcal H\)
by Proposition~\ref{prop:six-invertible}, contrary to \(b=1\).
Also, \(d_{(X^2)_{\mathcal H}}\) is zero or one by
Theorem~\ref{thm:complement}. The value one would give an
invertible summand. Since every integral simple of dimension
at most five belongs to \(\mathcal H\), all simple summands
of \(X^2\) have dimension at least six.

\subsection{A character congruence and a repeated summand}
\label{sec:six-repeated}

\begin{lemma}\label{lem:six-character-congruence}
Suppose \(L=\pm6\) and a simple object \(W\) occurs with
multiplicity \(m\) in \(X^2\). Let \(q\) be a positive integer dividing the
dimension of every other simple constituent of \(X^2\).
Then
\[
 (d_W,m,q)\notin\{(8,1,7),(16,1,5),(8,2,5)\}.
\]
\end{lemma}

\begin{proof}
Suppose one of these triples occurs. By symmetry of the
\(S\)-matrix, \(6\chi_X(V)=d_V\chi_V(X)\) for every simple \(V\).
Since \(q\) is coprime to six, \(q\mid\chi_X(V)\) for the
constituents other than \(W\).
Writing \(a=d_W/2\), we also have \(a\mid\chi_X(W)\), since
\(\gcd(d_W,6)=2\). Hence
\[
 \gamma=\frac{\chi_X(W)}{a\theta_X^4}
 \quad\text{is an algebraic integer},\qquad
 ma\gamma\equiv1\pmod q,
\]
where the congruence uses
\(\chi_X(X^2)=\chi_X(X)^2=\theta_X^4\) by \(L=\pm6\).
In each triple \(2ma\equiv1\pmod q\), so
\(\gamma\equiv2\pmod q\).
Every conjugate of \(\chi_X(W)\) has modulus at most
\(d_W\), since it is an eigenvalue of the integral fusion
matrix of \(W\). Thus all conjugates of \((\gamma-2)/q\)
have modulus at most \(4/q<1\), giving \(\gamma=2\).

It follows that \(|S_{XW}|=6d_W\). Equality in the triangle
inequality for the balancing formula makes the monodromy scalar.
Hence \(WW^*\) centralizes \(X\)~\cite[Proposition~3.22]{DGNO} and belongs to the symmetric
center of \(\E\), thus to \(\mathcal H\). Since \(b=1\),
\[
 \pair{WX^*}{WX^*}=\pair{WW^*}A=1.
\]
This is impossible since \(WX^*\) contains \(X\) and has
strictly larger dimension.
\end{proof}

\begin{lemma}\label{lem:six-three-weights}
If the normalized self-braiding has exactly three distinct
eigenvalues, each of spectral dimension at least six, then
the spectral dimensions and \(L\) occur in the following table,
up to complex conjugation.
\[
\begin{array}{@{}cc@{}}
 \toprule
 \text{Spectral dimensions}&L\\
 \midrule
 (6,12,18)&6\omega+30\omega^2\\
 (6,15,15)&6+30u,\quad u\text{ a root of unity},\quad u\ne1\\
 (8,14,14)&-6\\
 (10,10,16)&6\\
 \bottomrule
\end{array}
\]
\end{lemma}

\begin{proof}
If the three terms of the normalized trace together with
\(-6\) form a nonminimal relation, a weight six at phase one
cancels \(-6\), and the other terms have opposite phases and
weights fifteen. The inverse square \(u\) of either phase
cannot be one, since all three phases are distinct.
For a minimal relation, Lemma~\ref{lem:nine-mann-four}
puts all phases in \(\mu_6\). Exactly two real phases are
impossible by the imaginary part of the trace. With one real phase
\(\varepsilon\), the nonreal phases have equal weights \(v\).
An opposite pair would contradict minimality. Otherwise
\(\varepsilon(36-2v)\pm v=6\), giving \(v=14\) or \(10\)
and the last two rows. With three nonreal phases the upper
and lower half-planes have weight eighteen each. Take two
phases in the upper half-plane, of real parts \(1/2,-1/2\)
and weights \(a,b\). Then \(a+b=18\) and comparison of real parts gives
\(a-b\pm18=12\), forcing \((a,b)=(6,12)\) with the plus
sign. This gives the first row. The values of \(L\) follow by
summing the weighted inverse squares.
\end{proof}

\begin{proposition}\label{prop:six-repeated}
If \(X^2\) has no invertible constituent, there are no simple
objects \(T,P\) satisfying
\[
 A=\one+2T+P,\qquad d_T=10,\quad d_P=15.
\]
\end{proposition}

\begin{proof}
Recall that each copy in \(X^2\) has dimension at least six.
The decomposition of \(A\) gives
\[
 L=1+20\theta_T+15\theta_P\equiv1\pmod5,
 \qquad \pair{X^2}{X^2}=\pair A A=6.
\]
The sum of the squares of the multiplicities in \(X^2\)
is therefore six. Either \(X^2\) has six distinct simple
summands or \(X^2=2R+S+V\) for pairwise distinct simples.

In the first case all six dimensions are six. We have
\(\sum_j\lambda_j=1\) and \(L=6z\) for
\(z=\sum_j\lambda_j^{-2}\). Thus \(z\equiv1\pmod5\).
Squaring \(\sum_j\lambda_j^{-1}=1\) gives
\(z\equiv1\pmod2\). Hence \((z-1)/10\) is an algebraic
integer all of whose conjugates have modulus at most \(7/10\).
This gives \(z=1\), so
\(20\theta_T+15\theta_P=5\). Equality in the reverse triangle
inequality yields \(\theta_T=1\) and \(\theta_P=-1\).

Consider the action of pure three-strand braids on
\(\Hom(X,XX^*X)\), of dimension six. Write
\[
 A_{12}=\sigma_1^2,\qquad
 A_{13}=\sigma_2\sigma_1^2\sigma_2^{-1},\qquad
 A_{23}=\sigma_2^2.
\]
For \(A_{12}\) and \(A_{23}\), after multiplication by
\(\theta_X^2\), the eigenvalues are the twists on \(A\)
with multiplicities \(1,4,1\), respectively, for
\(\one,T,P\). Indeed, a summand of multiplicity \(n\) in
\(XX^*\) contributes \(n^2\) by reciprocity. Thus \(\theta_X^2 A_{12}\) and \(\theta_X^2 A_{23}\)
have five-dimensional fixed spaces, whose intersection has
dimension at least four.
The product \(A_{12}A_{13}A_{23}\) is the full twist and
acts as \(\theta_X^{-2}\) by balancing. Hence
\[
 \theta_X^{-2}A_{13}
 =(\theta_X^2 A_{12})^{-1}(\theta_X^2 A_{23})^{-1}
\]
fixes the intersection.
Interchanging the last two strands identifies this operator
with the square of the normalized self-braiding on the first
two factors of \(\Hom(X,X^2X^*)\). Each simple channel of
\(X^2\) contributes once by reciprocity. Thus at least four
of the six \(\lambda_j^2\) equal one. This gives
\( |z|\ge4-2=2\), a contradiction.

Now suppose \(X^2=2R+S+V\), and put
\((r,s,v)=(d_R,d_S,d_V)\).
Balancing makes the two phases on \(R\) equal or opposite.
If they are opposite, the trace on \(S+V\) is six. The
resulting three-term relation is minimal, so
Lemma~\ref{lem:nine-mann-four} puts the phases in \(\mu_6\). Thus either \(s=v=6\) with phases
\(\exp(\pm\pi i/3)\), or \(|s-v|=6\) with real phases.
In the first case \(r=12\) and \(L=24u-6\), with \(u\)
the inverse square of a phase on \(R\). Reduction modulo five
gives \(u+2\equiv0\), impossible by the norm bound.
In the second case \(6\le r\le9\) and
\(L=36+2r(u-1)\). Hence \(u\equiv1\pmod5\), so \(u=1\)
by the same argument. This would give at most two eigenvalues,
contrary to Lemma~\ref{lem:nine-two-eigenvalues}.

If the two phases on \(R\) are equal, there must be three
distinct phases, with weights \(2r,s,v\).
In Lemma~\ref{lem:six-three-weights} the first and third rows
are excluded by \(L\equiv1\pmod5\), and the second has no
even weight at least twelve. Thus \(r=8\), \(s=v=10\),
and \(L=6\), contrary to
Lemma~\ref{lem:six-character-congruence}.
\end{proof}

\subsection{Three or four distinct summands}

\begin{proposition}\label{prop:six-rank-three}
The nonunit constituents of \(A\) cannot have dimensions
\((15,20)\) or \((14,21)\).
\end{proposition}
\begin{proof}
The equality \(\pair{X^2}{X^2}=\pair A A=3\) forces three
distinct simple summands and hence three distinct phases by
Lemma~\ref{lem:nine-two-eigenvalues}. We have \(L\equiv1\)
modulo \(q=5\) or \(7\), respectively.
The first row of Lemma~\ref{lem:six-three-weights} is impossible,
since the coefficient of \(\omega\) in the basis \(1,\omega\)
is \(\pm24\), not divisible by \(q\). In the second row, for
\(q=7\), \(5+30u\equiv0\) forces \(u=1\) since \(2(u-1)\equiv0\pmod7\).
For \(q=5\), comparison with \(L=1+15s+20t\) yields
\(3s+4t=1+6u\). Reduction modulo three gives \(t=1\), hence
\(s+1=2u\) and again \(u=1\). Finally \(L=-6\) requires
\(q=7\), and \(L=6\) requires \(q=5\). Both are excluded
by Lemma~\ref{lem:six-character-congruence}.
\end{proof}

It remains to treat
\begin{equation}\label{eq:six-A}
 A=\one+T+T'+P,\qquad d_T=d_{T'}=10,\quad d_P=15,
 \qquad T\not\cong T'.
\end{equation}
Here \(\dim\End(X^2)=4\), so \(X^2\) has four distinct constituents.
Indeed, two copies of a single simple would give at most two
eigenvalues. Write \(s,s',t\) for the twists of \(T,T',P\).
We have \(L=1+10s+10s'+15t\equiv1\pmod5\).

\begin{lemma}\label{lem:six-list}
After reordering the four simple summands of \(X^2\), their
weights and phases are
\[
 (6,10,10,10),\qquad
 (1,\epsilon,\epsilon\omega,\epsilon\omega^2),\quad
 \epsilon\in\{1,-1\}.
\]
In particular \(L=6\).
\end{lemma}
\begin{proof}
For \(W\subset X^2\) simple with \(5\nmid d_W\), symmetry of
\(S\) gives \(5\mid\chi_W(T),\chi_W(T'),\chi_W(P)\).
Consequently
\[
 |\chi_W(X)|^2=\chi_W(A)\equiv1\pmod5.
\]
Thus \(\chi_W(X)\ne0\). For \(d_W=7\), coprimality of \(6,7\)
forces scalar monodromy by~\cite[Lemma~7.1]{ENO}, impossible by the last paragraph of
the proof of Lemma~\ref{lem:six-character-congruence}.
For \(d_W=8\), write \(\chi_W(X)=3u\) with \(u\) integral,
by \(8\chi_W(X)=6\chi_X(W)\). Thus \(u\bar u\equiv4\pmod5\).
Every conjugate of \(u\bar u\) lies in \([0,4]\) by the
fusion matrix bound and cyclotomicity. The norm gives
\(u\bar u=4\) by applying it to \((u\bar u-4)/5\).
This again forces scalar monodromy.

Consider the five-term relation given by the trace and \(-6\).
If it is minimal, Mann's theorem~\cite{Mann1965} puts the phases
in \(\mu_{30}\). A nontrivial fifth component would force the coefficients of
\(1,\zeta_5,\ldots,\zeta_5^4\), after grouping terms over
\(\QQ(\zeta_6)\), to be equal by the minimal polynomial of
\(\zeta_5\). They cannot all vanish, by minimality of the
relation. Each group would therefore consist of one term,
necessarily of modulus six because one term is \(-6\). This
would give total weight \(24\) on the left. Thus all phases
are in \(\mu_6\).

To enumerate these phases, let
\(a_i,b_i\) be the total weights at \(\omega^i,-\omega^i\)
for \(i=0,1,2\), and \(m_i=a_i+b_i\).
Then \(a_i-b_i=(6+h,h,h)_i\) for an integer \(h\).
The equation \(L=m_0+m_1\omega+m_2\omega^2\equiv1\pmod5\)
and \(\sum m_i=36\) give
\[
 m_0\equiv1,\quad m_1\equiv m_2\equiv0\pmod5 .
\]
The three \(m_i\) have the same parity and hence are even.
Thus \(m_0=6,16,26,36\) and \(m_1,m_2\) are multiples of ten.
If \(m_1\) or \(m_2\) vanishes, then \(h=0\). The value
\(m_0=36\) is excluded by the two-eigenvalue lemma.
For \(m_0=16\) the two weights at \(1,-1\) total eleven and
five respectively, impossible. For \(m_0=26\) the other nonzero
direction requires five at each sign, also impossible.
For \(m_0=6\), a single copy of weight six at phase one
cancels \(-6\), contrary to minimality.
If both \(m_1,m_2\) are positive, they are either \(10,20\)
in some order or \(10,10\). A total of ten permits just one
copy, so \(|h|=10\). A total of twenty would then require a
weight five at one sign. Thus \(m_0=16\).
If \(h=-10\), then \(a_0=6\). If \(h=10\), the two remaining
copies both have phase one and their weights sum to sixteen.
Since seven and eight are excluded, their weights are six
and ten. In either case a copy of weight six cancels \(-6\),
again contradicting minimality.

The five-term relation must therefore split into a pair and
a triple. A cancelling pair on the left has equal weights \(v\).
The other two terms sum to six. As in the proof of
Proposition~\ref{prop:six-repeated}, they either have weights
six and six with phases \(\exp(\pm\pi i/3)\), or have real
phases with weights differing by six. The first gives
\(L=24u-6\), impossible modulo five. The second gives
\(L=36+2v(u-1)\) with \(6\le v\le9\), hence \(u=1\)
and only two phases. Here \(u\) is the inverse square of a
phase in the cancelling pair.
If the pair includes \(-6\), there is a weight six at phase one
and a vanishing triple of total weight thirty. A minimal
three-term relation among roots of unity is collinear or has
equal weights and phases spaced by \(2\pi/3\). This follows
from Mann's theorem and the single relation among
\(1,\omega,\omega^2\). In the collinear case \(L=6+30u\),
where \(u\) is the common inverse square of the three phases.
In the other case the three weights are ten and the phases
are \(v,v\omega,v\omega^2\), giving \(L=6\).

A determinant identity distinguishes these two cases.
On \(\Hom(X,X^2X^*)\) the operators
\(C=\theta_X^{-1}\sigma_1\) and
\(B=\theta_X^2\sigma_2^2\) satisfy \((CB)^2=1\), because
\((\sigma_1\sigma_2^2)^2\) is the full twist, acting as
\(\theta_X^{-2}\). By reciprocity their spectra give
\[
 \left(ss't\prod_j\lambda_j\right)^2=1.
\]
For \(L=6+30u\) one has \(2s+2s'+3t=1+6u\).
Reduction modulo two and the norm bound give \(t=\pm1\).
If \(t=1\), then \(1+s+s'=3u\), forcing \(u=1\) and only
two phases. If \(t=-1\), then \(s+s'=2+3u\).
Every conjugate of the right side has modulus at most two,
forcing \(u=-1\), since a primitive root of any order at least
three has a conjugate of real part at least \(-1/2\).
Thus \(\{s,s'\}=\{\omega,\omega^2\}\), and the three phases
other than the phase one have square \(-1\), contrary to
the determinant constraint.

Finally for \(L=6\) we have \(2s+2s'+3t=1\). Again \(t=\pm1\),
with \(s=s'=1\) if \(t=-1\) and
\(\{s,s'\}=\{\omega,\omega^2\}\) if \(t=1\).
Thus \(ss't=\pm1\). For an equilateral triple the determinant
constraint gives \(v^6=1\), proving the lemma.
\end{proof}

\subsection{Commuting projections for the negative spectrum}
\label{sec:six-negative}

\begin{proposition}\label{prop:six-negative}
Suppose \(d_X=6\), \(k=b=1\), and \(A\) has the decomposition
\eqref{eq:six-A} with \(T,T',P\) simple. Suppose \(X^2\) has
four distinct simple summands \(Y,V_1,V_2,V_3\)
of dimensions \(6,10,10,10\), with normalized braid eigenvalues
\[
 a=1,\qquad b_0=-1,\qquad c=-\omega,\qquad d=-\omega^2,
\]
respectively. Let \(E\) be the projection of \(X^2\) onto \(Y\).
Then \(E_1=E\otimes\id_X\) and \(E_2=\id_X\otimes E\)
commute on \(X^3\).
\end{proposition}

\begin{proof}
Return to the adjacent normalized generators \(C,D\) on
\(X^3\) and write
\[
 R=CD,\qquad Q=CDC,\qquad Z=R^3=Q^2.
\]
Conjugation by \(Q\) interchanges \(C,D\), and therefore
\(E_1,E_2\). To determine the relative positions of the
images of the two projections, we first compute traces on
composition factors of \(\Hom(W,X^3)\). We then pass to the
full multiplicity spaces using a bound on the rank of \(E_1\).
Only additivity of trace is needed for the first step.

The spectral dimensions of \(C\) are \(36,60,60,60\).
The normalized crossing, its inverse and \(E\) have categorical
trace six, so their partial traces are \(\id_X\) by simplicity.
Closing the outer strands and using \(CE_1=E_1C=E_1\) gives
\begin{equation}\label{eq:negative-traces}
 \begin{gathered}
 \Tr R=\Tr(CD^{-1})=6,\\
 \Tr(E_1Q)=\Tr(E_1D)=\Tr(E_1E_2)=6.
 \end{gathered}
\end{equation}
For each \(V_i\), the left side of~\eqref{eq:negative-characters}
is divisible by five since \(6\chi_X(V_i)=10\chi_{V_i}(X)\).
The inverse-square sum \(L\) is six, so
\(\chi_X(X^2)=\theta_X^4\). Subtracting the contributions of the
three \(V_i\) yields \(\chi_X(Y)/\theta_X^4\equiv1\pmod5\).

\emph{Dimensions of the irreducible factors.}
On an irreducible factor of dimension \(n\) let \(z\) be the
scalar of \(Z\), and write \(d(M)\) for the dimension of the
matrix centralizer of \(M\). We have
\[
 d(R)+d(C)+d(Q)\le n^2+2.
\]
To prove this bound, consider the conjugation actions \(g_i\) of
\(R,C,Q^{-1}\) on traceless matrices, a space \(U\) of dimension
\(n^2-1\). Their product is one and their common fixed space
vanishes by irreducibility. The map
\[
 \bigoplus_i\operatorname{im}(1-g_i)\longrightarrow U,\qquad
 (v_1,v_2,v_3)\longmapsto v_1+g_1v_2+g_1g_2v_3
\]
is surjective. Indeed, by the trace pairing an element orthogonal
to the image is fixed successively by \(g_1,g_2,g_3\).
The kernel contains the injective image of
\(v\mapsto((1-g_i)v)_i\). Counting dimensions yields the inequality.

The relations \(R^3=Q^2=zI\) and \(C^6=I\) make \(R,Q,C\)
diagonalizable. The first two matrices have at most three
and two eigenvalues, respectively, and the spectrum of \(C\)
lies in \(\{a,b_0,c,d\}\). Since the centralizer dimension is
the sum of the squares of the eigenvalue multiplicities,
Cauchy--Schwarz gives
\((1/3+1/4+1/2)n^2\le n^2+2\), hence \(n\le4\).
For \(n=2,3,4\), the minimum possible triples of centralizer
dimensions \((d(R),d(C),d(Q))\) are
\((2,2,2),(3,3,5),(6,4,8)\), respectively. Each triple
sums to \(n^2+2\), so \(C\) has simple spectrum and the
multiplicities for \(R,Q\) differ by at most one for each
matrix. For \(n>1\), write \(\delta=\det C\).
Since \(\det R=\delta^2\) and \(\det Q=\delta^3\), we obtain
\[
\begin{array}{@{}cccc@{}}
 \toprule
 n & z & \operatorname{tr}R & \operatorname{tr}R^2\\
 \midrule
 2 &-\delta^3 &\delta &-\delta^2\\
 3 &\delta^2 &0&0\\
 4 &\rho^3 &\rho&-1\\
 \bottomrule
\end{array}
\]
where \(\rho=\pm i\) is the repeated eigenvalue of \(R\) in
dimension four. For \(n=2\), \(\det Q=-z\), and the missing cube root of \(z\)
in the spectrum of \(R\) is \(z/\delta^2=-\delta\). For
\(n=3\), the three eigenvalues of \(R\) have product \(z\).
For \(n=4\), \(\delta=-1\), so
\(\rho^4=\det R=1\) and \(z^2=\det Q=-1\).
In dimension one \(C=D\), so \(z=1\).

\emph{Factors containing the eigenvalue one.}
On such a factor \(E_1\) has rank one. Put
\(q_0=\operatorname{tr}(E_1Q)\) and
\(h_0=\operatorname{tr}(E_1E_2)\). Since
\(E_1=(C+C^{-2})/2\), \(CQ=R^2\), and
\(E_2=QE_1Q^{-1}\), we have
\[
 q_0=\frac{\operatorname{tr}R^2+\operatorname{tr}C}{2},
 \qquad h_0=q_0^2/z.
\]
The first identity also uses
\(\operatorname{tr}(C^{-2}Q)=\operatorname{tr}D=\operatorname{tr}C\).
These identities give
\[
\begin{array}{@{}cccc@{}}
 \toprule
 \operatorname{Spec}(C)&z&q_0&h_0\\
 \midrule
 \{a\},\{a,c\},\{a,d\},\{a,c,d\}&1&1&1\\
 \{a,b_0\}&1&-1/2&1/4\\
 \{a,b_0,c\}&\omega^2&-\omega/2&1/4\\
 \{a,b_0,d\}&\omega&-\omega^2/2&1/4\\
 \{a,b_0,c,d\}&\pm i&0&0\\
 \bottomrule
\end{array}
\]
In the first row only the singleton is irreducible.
For the other three spectra, \(F=(I+Q)/2\) is a rank-one
idempotent by the multiplicities and determinant of \(Q\), with
first diagonal entry one in a \(C\)-eigenbasis.
In dimension two its other diagonal entry vanishes. In dimension
three, \(\operatorname{tr}(CF)=1\) since
\(\operatorname{tr}(CQ)=0\) and \(\operatorname{tr}C=2\).
This and \(\operatorname{tr}F=1\) force both other diagonal
entries to vanish. A zero diagonal entry of a rank-one matrix
makes its corresponding row or column zero. Thus \(C\) and
\(Q=2F-I\) preserve a proper coordinate hyperplane or line,
contradicting irreducibility since \(D=C^{-1}QC^{-1}\).

Only the second row has \(\operatorname{Re}q_0<h_0\), and all
others have equality. Since \(\Tr(E_1Q)=\Tr(E_1E_2)=6\),
the second row has multiplicity zero. The imaginary part of
\(\Tr(E_1Q)\) gives equal weighted multiplicities \(t\) for
the two triples.
The trivial factor has weight \(6-t/2\), so \(0\le t\le12\).
The four-dimensional factors with \(z=i\) have the same total
weight as those with \(z=-i\), since \(\Tr R=6\) and all remaining contributions
belong to \(\QQ(\omega)\), which does not contain \(i\).
Equation~\eqref{eq:negative-characters} now gives
\[
 \frac{\chi_X(Y)}{\theta_X^4}
   =\frac{6-t/2-t}{6}=1-t/4\equiv1\pmod5.
\]
As \(t/20\) is a rational algebraic integer, \(20\mid t\)
and hence \(t=0\). The trivial factor has weight six. Since
\(\Tr E_1=36\), the four-dimensional factors have total weight
fifteen for each of the central scalars \(i\) and \(-i\).

\emph{Factors without the eigenvalue one.}
On these factors \(-C,-D\) have order dividing three and give
a representation of \(\Gamma\) as in Proposition~\ref{prop:cubic-six}.
Let \(l_j\) denote the weight of the one-dimensional type with
\(-C=\omega^j\), let \(m_j\) denote the weight of the pair
missing \(\omega^j\) in the spectrum of \(-C\), and let \(w\)
be the weight of the triple. Here \(j\in\ZZ/3\ZZ\).
Subtracting the already determined contributions to the spectral
dimensions and \(\Tr R\) gives
\[
 l_j+\sum_{i\ne j}m_i+w=30,\qquad
 \sum_j(l_j+m_j)\omega^{-j}=0 .
\]
In particular \(l_j-m_j\) is constant and \(l_j+m_j\) is
constant, so \(l_j=l\) and \(m_j=m\).

By the character table in Proposition~\ref{prop:cubic-six},
the traces of \(CD^{-1}=(-C)(-D)^{-1}\) on these singletons,
pairs and triples are \(1,0,-1\), respectively.
On the four-dimensional factors
\(D^{-1}=D^3-D^2+I\). We have
\(\operatorname{tr}(CD^2)=\operatorname{tr}Q=0\) and
\[
 \operatorname{tr}(CD^3)=\operatorname{tr}(RC^2)
 =\operatorname{tr}(QR^{-1}Q)=\operatorname{tr}(R^2)=-1,
\]
using \(D=RCR^{-1}\). As \(\operatorname{tr}C=1\), the
four-dimensional contribution vanishes. Hence~\eqref{eq:negative-traces} gives \(3l=w\), while the spectral
dimensions give \(l+2m+w=30\). The negative pairs have central
scalar \(-1\), and the negative singletons and triple have scalar
one. Equation~\eqref{eq:negative-characters} at \(b_0\) gives
\[
 5\mid (l-2m+w)/6=(30-4m)/6 .
\]
It follows that \(15\mid m\), and the only nonnegative integral
solution of \(4l+2m=30\) is then \(m=15\), \(l=w=0\).

\emph{Commutation on the multiplicity spaces.}
For each simple \(W\), the rank of \(E_1\) on
\(\Hom(W,X^3)\) equals \(\pair W{YX}\).
The sum of the squares of these ranks is
\[
 \pair{YX}{YX}=\pair{YY^*}A\le4,
\]
since \(YY^*\) has dimension thirty-six and every nonunit
constituent of the multiplicity-free object \(A\) has dimension
at least ten. Rank two would force \(YX=2W\) and \(d_W=18\).
This is impossible. On each \(\Hom(W,X^3)\) the central
operator \(Z\) is scalar, whereas the weighted ranks of
\(E_1\) at \(1,i,-i\) are \(6,15,15\), respectively.
Thus the rank of \(E_1\) on every such space is at most one.

If the central scalar is one, all composition factors are
trivial since \(l=w=0\).
Diagonalizability then gives \(C=D=I\). If it is \(-1\), both
projections vanish. For scalar \(\pm i\) the rank is at most
one and \(\operatorname{tr}(E_1Q)=0\) by additivity.
Thus \(E_1QE_1=\operatorname{tr}(E_1Q)E_1=0\), the rank-one
identity also holding for a zero projection. Since \(Q^2\) is scalar and
\(E_2=QE_1Q^{-1}\), both \(E_1E_2\) and \(E_2E_1\)
vanish. This proves the asserted commutation.
\end{proof}

\subsection{The subalgebra defined by a projection}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:six}]
By Lemma~\ref{lem:six-list} and Proposition~\ref{prop:six-positive}
only the negative spectrum remains. Take \(E\) from
Proposition~\ref{prop:six-negative}. We show directly why the
commutation \(E_1E_2=E_2E_1\) is impossible.

Consider the internal endomorphism algebra \(A=XX^*\) from
Theorem~\ref{thm:complement}, with action
\(\ell:A X\to X\) by contraction. Define a subobject \(K\) of
\(A\) by taking all maps \(f:U\to A\) for which the corresponding
action \(l_f=\ell(f\otimes\id_X):UX\to X\) satisfies
\begin{equation}\label{eq:six-linear}
 E(l_f\otimes\id_X)=(l_f\otimes\id_X)(\id_U\otimes E).
\end{equation}
More explicitly, on each simple label \(U\) take the linear
subspace of \(\Hom(U,A)\) satisfying this equation.
The unit belongs to \(K\). If \(f:U\to A\) and \(g:V\to A\)
satisfy~\eqref{eq:six-linear}, then so does \(m(f\otimes g)\).
Indeed, the corresponding action is \(l_f(\id_U\otimes l_g)\),
to which we apply~\eqref{eq:six-linear} twice. Thus \(K\)
is a subalgebra.

Bending the first output and last input of \(E\) gives the map
\[
 e:X^*X\to XX^*,\qquad
 e=(\mathrm{ev}_X\otimes\id_{XX^*})
      (\id_{X^*}\otimes E\otimes\id_{X^*})
      (\id_{X^*X}\otimes\mathrm{coev}_X).
\]
Its action is \(l_e=(\mathrm{ev}_X\otimes\id_X)
(\id_{X^*}\otimes E)\). The commutation of the adjacent
projections is exactly~\eqref{eq:six-linear} for \(f=e\)
after contracting the first output against \(X^*\).
Hence \(\operatorname{im}e\subseteq K\). The map \(E\mapsto e\)
is a linear isomorphism by rigidity, taking the identity to
\(\mathrm{coev}_X\mathrm{ev}_X\). The maps \(X^*X\to XX^*\) factoring through \(\one\) form a
line by simplicity of \(X\). Since \(E\) is a nonzero proper
projection, \(e\) has a nonunit constituent in its image.
In particular \(K\ne\one\).

We claim that \(K\) is closed under duals as a subobject of
the multiplicity-free object \(A\). The only possible problem
is \(T^*=T'\) in~\eqref{eq:six-A}. In that case \(s=s'\),
so the last paragraph of Lemma~\ref{lem:six-list} gives
\(s=s'=1,\ t=-1\).
On \(\Hom(X,X^2X^*)\), the operators \(C,B\) from that proof
satisfy \(B^2=(CB)^2=1\). Hence \(BCB=C^{-1}\), and \(B\)
commutes with the spectral projection of \(C\) for the eigenvalue
one, namely \(E\otimes\id_{X^*}\). The vector
\(\id_X\otimes\mathrm{coev}_X\) is fixed by \(B\), so its image
under this projection is fixed too. On the last two factors \(B\) acts by the twist of \(A\).
Contracting the first output against \(X^*\) therefore gives
\(\theta_A e=e\), so \(e\) has image in \(\one+T+T'\).

Both \(T\) and \(T'\) must occur in that support. Indeed, if only
one occurred, call it \(U\) and write \(E=\alpha\id+J\), with
the bent map for \(J\) factoring through \(U\).
Then \(\Tr J=\Tr(J^2)=0\). To see this, unbending gives
\(J=(\id_X\otimes l)(r\otimes\id_X)\) with
\(r:X\to XU,\ l:UX\to X\). Closing the right-hand \(X\)
in \(J\) or \(J^2\) contracts respectively \(l\) or two successive
actions into a map \(U\to\one\) or \(U^2\to\one\). Both Hom
spaces vanish since \(U\) is nontrivial and not self-dual.
But then \(6=\Tr E=36\alpha\) and
\(6=\Tr(E^2)=36\alpha^2\), a contradiction. Hence \(K\)
contains the full dual pair and is dual-closed as claimed.

Since \(A\) is multiplicity-free, the projection onto \(K\) is
a full isotypic projection. Since \(K\) is closed under duals,
its complement is orthogonal to \(K\) for the trace pairing. Thus projecting both factors of the inverse
copairing \(e_A\) onto \(K\) gives the inverse of the restricted
pairing, as in Theorem~\ref{thm:complement}. Since \(K\) is a
unital subalgebra, the same separability idempotent construction
realizes \(X^*\otimes_K X\) as a summand of \(X^*X\) of
dimension \(36/d_K\). In particular \(36/d_K\) is integral.
The possible dimensions of \(K\) are
\(1,11,16,21,26,36\), so \(K=A\).

Finally an \(A\)-linear endomorphism of \(X X\) for the action
on the first factor is \(\id_X\otimes h\) with \(h\in\End(X)\).
Indeed, in~\eqref{eq:six-linear} take \(U=A,f=\id_A\) and
precompose with
\(d_X^{-1}(\id_X\otimes\widetilde{\mathrm{coev}}_X\otimes\id_X)\).
The left side becomes \(E\), while the right side is the
identity on the first factor times the normalized partial trace
of \(E\) over that factor. Since \(X\) is simple, \(E\) would
be scalar. This is the required contradiction.
\end{proof}

\section{Squared dimension forty-five}\label{sec:45}

In a counterexample with \(M\in\{45,48\}\), descent gives \(k=1\). Theorem~\ref{thm:six}
then raises the lower bound for the dimension of a noninvertible
simple in the core from six to ten. This leaves just two possibilities
for the dimension \(b\) of the part of \(XX^*\) in \(\mathcal H\).

\begin{lemma}\label{lem:last-orbits}
Suppose \(M\in\{45,48\}\) and \(\E=\gen X\) is not weakly
group-theoretical. Then \(k=1\), \(G[X]\) is trivial and
\(b\in\{1,3\}\). Every constituent of \(A\) outside \(\mathcal H\)
has dimension in \(\mathcal P\setminus\{6\}\). If \(b=3\), then
\(A\) is multiplicity-free, and for \(u=M/3-1\) its list of
nonunit dimensions is either \((2,3u)\) or \((2,u,2u)\).
\end{lemma}

\begin{proof}
In Theorem~\ref{lem:descent}, \(k>1\) would give a counterexample
of squared dimension five for \(M=45\), or twelve or three for
\(M=48\). Theorem~\ref{thm:small-interval} excludes these values.
For a stabilizer of odd prime order, Lemma~\ref{lem:general-stabilizer}
leaves only order three for \(M=45\), again reducing to five.
For \(M=48\) a stabilizing involution would reduce to twelve or
twenty-four. Thus \(G[X]\) is trivial in both cases.

Theorem~\ref{thm:six} excludes dimension six outside \(\mathcal H\)
and, by Lemma~\ref{lem:core-pointed}, among noninvertibles of
\(\B\). Thus \(M/b-1\) is a nonempty sum of elements of
\(\mathcal P\setminus\{6\}\). Among the proper divisors of \(M\)
the only possibilities for \(M/b\) are fifteen for \(M=45\)
and sixteen for \(M=48\). This gives \(b=1\) or \(3\).

Suppose \(b=3\). Since the stabilizer of \(X\) is trivial,
\(A_{\mathcal H}\) consists of the unit and a simple of dimension
two. The pointed part of \(F(A)\) is the sum over a group of
order three, each label occurring once. Denote this group by
\(L_0\) to distinguish it from the twist sum \(L\).
The two nonidentity labels form one \(G\)-orbit, since they are
the image of the two-dimensional simple. The rest of \(F(A)\)
is a single free \(L_0\)-orbit of three simple objects of dimension
\(u\), since \(u=14\) or \(15\) is less than twice the minimum
allowed dimension. The action of \(G\) on this orbit is nontrivial.
Indeed, if \(g\in G\) fixed every label \(Y\) in it, then
\((ga)Y=g(aY)=aY\) for every \(a\in L_0\), forcing \(ga=a\)
by freeness. Thus the \(G\)-orbits on the three labels have sizes
\(3\) or \(1,2\). Since \(F(A)\) is multiplicity-free, each
orbit contributes one simple to \(A\), with multiplicity one.
\end{proof}

\begin{theorem}\label{thm:45}
Every simple object of dimension \(3\sqrt5\) generates a weakly
group-theoretical fusion subcategory.
\end{theorem}
\begin{proof}
Suppose otherwise. By Lemma~\ref{lem:last-orbits} we have
\(b=1\) or \(3\). In the latter case \(\dim\End(A)\le4\), so~\eqref{eq:norm-square} permits at most four terms in the trace.

In~\eqref{eq:copytrace}, group the phases at the prime five
as in~\eqref{new:eq:prime-column}. After dividing by
\(\varepsilon_5\), the five distinguished coefficients are
\[
 z,\qquad z+3,\ z+3,\qquad z-3,\ z-3 .
\]
Theorems~\ref{thm:small-interval}, \ref{thm:twentyfive}
and~\ref{thm:six} place each summand of weight at most six in
\(\mathcal H\). Their total weight is therefore at most \(b\) by
Theorem~\ref{thm:complement}.
If \(b=3\), four terms cannot suffice. Indeed, \(z=0\)
requires four coefficients of modulus three, at most one of
which can be a singleton. For \(z=\pm3\) the moduli \(3,6,6\)
require at least five terms, and otherwise all five coefficients
are nonzero.

Let \(b=1\). If \(X^2\) contains an invertible, then
\(X^2=gA\) by Lemma~\ref{lem:invertible-square}, with one unit
weight and at most four other weights, all at least ten.
For \(z=0,\pm3\) every nonzero coefficient requires at least
two terms. Otherwise five singletons are required. The only unit
weight must occur at \(z\) because the other moduli repeat, but
then \(|z\pm3|\le4\), a contradiction.

Now suppose that \(X^2\) contains no invertible. Every weight is at
least seven, so there are at most six terms. For \(z=0\)
we need eight terms. For \(z=\pm3\) each of the three nonzero
coefficients must use two terms. When two terms of weights
\(u,v\ge7\) have resultant of modulus \(a=3\) or \(6\), the
rational algebraic integer \((a^2-u^2-v^2)/(uv)\) is less
than \(-1\), so the phases are opposite and their total weight
is at least \(14+a\). This gives total weight at least
\(17+20+20>45\).
In all other cases at least one of the two coefficients of each
type \(z+3,z-3\) is a singleton. Their difference is six, so
the same argument shows that these singletons lie on the same
ray, with moduli differing by six. Hence \(|z|\ge10\) and
the five moduli sum to \(5|z|\ge50\), again impossible.
\end{proof}

\section{Squared dimension forty-eight}\label{sec:fortyeight}

Multiplying the trace equation for \(M=48\) by \(i\) puts its
right-hand side in the Eisenstein integers. We use their two
integral coordinates to compare the spectrum on \(X^2\) with the
twists on \(XX^*\). The surviving possibilities are distinguished
by the pure braid action on \(XX^*X\) and the cubic braid action
on \(X^3\).

\begin{theorem}\label{thm:fortyeight}
Every simple object of dimension \(4\sqrt3\) generates a weakly
group-theoretical fusion subcategory.
\end{theorem}

\begin{proof}
Suppose \(d_X=4\sqrt3\) and \(\E=\gen X\) is a counterexample.
Write \(D\) for the list of nonunit dimensions in \(A\), counted
with multiplicity. For \(b=1\) we partition \(47\) into members of
\(\mathcal P\setminus\{6\}\). For \(b=3\) we use
Lemma~\ref{lem:last-orbits} with \(u=15\). This gives
\[
\begin{array}{@{}cl@{}}
 \toprule
 b&D\\
 \midrule
 1&(12,35),\ (14,33),\ (21,26),\ (10,15,22),\ (12,14,21),\\
  & (12,15,20),\ (14,15,18),\ (10,10,12,15)\\
 3&(2,45),\ (2,15,30)\\
 \bottomrule
\end{array}
\]
As in the proof of Theorem~\ref{thm:45}, the terms of weight at
most six in~\eqref{eq:copytrace} have total weight at most \(b\).
There are at most \(1+|D|\le5\) terms altogether. Indeed, if \(A\)
is multiplicity-free this follows from~\eqref{eq:norm-square}.
The only other possibility is that the two tens represent the
same simple, so \(\dim\End(X^2)=7\). Seven pairwise nonisomorphic
summands would have total dimension at least \(49\) unless an
invertible occurred, in which case \(X^2=gA\). Thus the
multiplicities in this case are \(2,1,1,1\), giving five terms.

\emph{Reduction to sixth roots.}
Set \(\omega=\exp(2\pi i/3)\). The trace is
\[
 \sum_j w_j(i\lambda_j)=4(\omega-\omega^2).
\]
No weight can equal four. This target cannot
be written using one or two of the allowed weights, even if we
change the phases. Its modulus \(4\sqrt3\) rules out a single term.
For two terms of weights \(u,v\) we would have
\[
 u^2+v^2+tuv=48,\qquad t\in\{-2,-1,0,1,2\},
\]
since the phase ratio plus its inverse is a rational algebraic
integer. The cases \(t=\pm2\) would make \(48\) a square, and
\(t=0\) would imply \(3\mid u,v\), hence \(9\mid48\).
For \(t=\pm1\), two successive reductions modulo two force
\(4\mid u,v\). Dividing by sixteen leaves a quadratic form of
value three, which forces one of \(u/4,v/4\) to be one.

Remove vanishing subsums until none remains. In the resulting relation all
\(i\lambda_j\) lie in \(\mu_6\). Indeed, prime powers beyond
the square-free part of a common conductor can be stripped by
linear independence as in the proof of Theorem~\ref{thm:twentyseven},
with base conductor six. For a further prime \(l\ge5\),
collection by \(l\)-th exponents forces all \(l\) coefficients
to be equal after moving the target to the constant term.
If nonzero this requires \(l=5\). At least three nonconstant
coefficients are singletons. The constant coefficient must then
contain one original term in addition to the target, since
\(4\sqrt3\) is irrational. But comparison with a nonconstant
singleton would express the target with two terms.

A removed subsum necessarily consists of a cancelling pair of
equal weights \(u\), leaving three terms, so this occurs only
for \(D=(10,10,12,15)\). Grouping the remaining terms in the
directions \(1,\omega,\omega^2\) gives signed totals
\(z,z+4,z-4\) for some \(z\in\ZZ\), since
\(1+\omega+\omega^2=0\) is the only rational relation up to
scaling. If all three totals are nonzero, their absolute values
are the remaining weights. In the absence of an invertible these
are all at least seven, so \(|z|\ge11\) and \(3|z|+2u=48\).
The latter equality makes \(z\) even, giving \(3|z|+2u\ge50\).
With an invertible the weights would be \(1,10,10,12,15\).
Cancelling the tens leaves \(1,12,15\), whose range exceeds eight.

If one total vanishes, the other two have absolute values \(4,4\)
or \(4,8\). There must be a singleton, necessarily of weight eight.
Thus \(z=\pm4\), no invertible occurs, and the two other terms
have opposite signs and weights differing by four. Their sum of
weights is at least eighteen, so \(7\le u\le11\).
Conjugating the original trace replaces \(i\lambda_j\) by
\(-\overline{i\lambda_j}\) and \(z\) by \(-z\). We may therefore
take \(z=4\). The unsigned totals in the directions
\(1,\omega,\omega^2\) are \(40-2u,8,0\). Hence
\[
 L=\sum_j w_j\lambda_j^{-2}=2u(1+v)-40-8\omega,
\]
where \(v\) is the inverse square of a phase on the cancelling pair.
By~\eqref{eq:twentyfive-twists}, \(L/(4\sqrt3)\) is an algebraic
integer. The same holds for \((40+8\omega)/(4\sqrt3)\), since
\(5+\omega\) is divisible by \(1-\omega\), an associate of
\(\sqrt3\) in the cyclotomic integers. If \(3\nmid u\), it follows
that \((1+v)/\sqrt3\) is integral.
The conjugates of its squared modulus lie in \([0,4/3]\).
After subtracting one they lie in \([-1,1/3]\). The norm
argument forces the squared modulus to be zero or one.
Hence \(|1+v|^2\) is zero or three, so \(v=-1\) or
\(v+v^{-1}=1\). Thus \(v\in-\mu_3\), and both phases
\(i\lambda_j\) of the pair lie in \(\mu_6\).
If \(3\mid u\), then \(u=9\), and divisibility by four
gives \((1+v)/2\) integral. Hence \(v=\pm1\).
The only additional case is \(v=1\), with
\(L=-4-8\omega\) up to conjugation.

\emph{The twist comparison.}
In both cases \(L\in\ZZ[\omega]\) and \(48\mid |L|^2\), since
\(|L|^2/48\) is a rational algebraic integer. Write
\(D=(d_1,\ldots,d_s)\), with one twist \(\theta_j\) for each
entry, so
\[
 L=1+\sum_{j=1}^s d_j\theta_j.
\]
For this equality it suffices to test \(\theta_j\in\mu_6\).
Indeed, after removing any vanishing subsums among the nonunit
terms, the preceding conductor argument applies to the target
\(L-1\). A fifth component would require four equal singleton
weights, absent from the lists. A removed subsum cannot exhaust
the list since \(L\ne1\). A vanishing triple would require three
equal weights or one equal to the sum of the other two by
Lemma~\ref{lem:nine-mann-four}, neither of which occurs among
the triples in the four-entry list. Thus the only possible
removal is a pair of tens with opposite twists. Such a pair
can be replaced by opposite sixth roots for the test.

When \(i\lambda_j\in\mu_6\), write \(m_j\) for the unsigned
total in direction \(\pm\omega^j\), \(0\le j\le2\).
The signed totals are \(z,z+4,z-4\), so
\(3z\equiv48\pmod2\) and \(|3z|\le48\).
Thus \(z\) is even with \(-16\le z\le16\). We have
\[
 L=-m_0-m_1\omega-m_2\omega^2,\qquad m_0+m_1+m_2=48.
\]
For each \(D\) and each of the \(6^s\) assignments of twists,
write \(L=a+c\omega\). As above, conjugation interchanges \(m_1,m_2\) and negates \(z\).
It also negates \(c\), so we may take \(c\ge0\).
Keep the assignments with \(48\mid a^2-ac+c^2\) and set
\[
 m=\frac{48+a+c}{3},\qquad
 (m_0,m_1,m_2)=(m-a,m-c,m),\qquad
 (r_0,r_1,r_2)=(z,z+4,z-4).
\]
For each even \(z\) in the indicated range, the six weights
\((m_j\pm r_j)/2\) must be nonnegative integers. At most \(1+s\)
can be positive, and those between one and six must sum to at
most \(b\). Indeed, each such total consists entirely of simple
summands of weight at most six. These tests give the five rows
below. The last two columns record the unsigned totals and the
signed parameter when all \(i\lambda_j\) lie in \(\mu_6\).
\[
\begin{array}{@{}ccccc@{}}
 \toprule
 D & (\theta_j) & L & (m_0,m_1,m_2) & z\\
 \midrule
 (12,14,21)&(-1,1,1)&24&(0,24,24)&0\\
 (12,15,20)&(-1,1,1)&24&(0,24,24)&0\\
 (10,10,12,15)&(1,1,-1,1)&24&(0,24,24)&0\\
 (12,15,20)&(\omega^2,1,\omega)&4+8\omega&(16,12,20)&-16\\
 (10,10,12,15)&(\omega,\omega,\omega^2,1)&4+8\omega&(16,12,20)&-16\\
 \bottomrule
\end{array}
\]
For the exceptional pair with \(v=1\), the direct test of
\(L=-4-8\omega\) for \(D=(10,10,12,15)\) gives only the conjugate
of the last twist assignment. No surviving row has opposite twists
on the two tens, so the tested twists are the actual ones.
The function \texttt{check\_48} in the accompanying script
\texttt{anc/verify\_integral\_cores.py} implements both tests
in the basis \(1,\omega\).

\emph{The three pure braids.}
On \(H=\Hom(X,XX^*X)\) set \(P_{12}=\theta_X^2A_{12}\),
\(P_{23}=\theta_X^2A_{23}\) and \(P_{13}=\theta_X^{-2}A_{13}\)
in the notation of Proposition~\ref{prop:six-repeated}. Then
\(P_{12}P_{13}P_{23}=I\). The adjacent operators have the twists
on \(A\) as eigenvalues, and the outer operator has the eigenvalues
\(\lambda_j^2\). A simple of multiplicity \(r\) in the relevant
tensor product contributes \(r^2\) eigenvalues by reciprocity.

For \(L=24\), each adjacent operator has a one-dimensional
\((-1)\)-eigenspace and fixes its complement of codimension one.
Since \(\dim H\ge4\), the common fixed space is nonzero and
\(P_{13}\) has eigenvalue one. This contradicts
\(\lambda_j^2\in-\mu_3\) for every \(j\).

In the last row, both adjacent determinants belong to \(\mu_3\).
But \(\dim H=5\) or \(7\), so \(\det P_{13}\in-\mu_3\) when all
\(\lambda_j^2\in-\mu_3\). In the exceptional case the cancelling
pair contributes two squares equal to one, while the other three
squares lie in \(-\mu_3\). If a simple is repeated in \(X^2\),
balancing gives the same phase square on its two copies. The
additional two occurrences in \(H\) therefore do not change the
parity. In either case the product of the three determinants
cannot be one.

\emph{The remaining cubic spectrum.}
The remaining row has \(D=(12,15,20)\). We treat \(z=-16\).
For its conjugate use \(iR_X\) in place of \(-iR_X\) throughout
and interchange \(\omega,\omega^2\).
The three signed totals are \(-16,-12,-20\), so \(-iR_X\) has
weights \(16,12,20\) at \(1,\omega,\omega^2\), respectively.
Here \(\dim H=4\) and \(X^2\) has four distinct simple summands,
since a single simple of multiplicity two cannot give three phases.
The twist column gives \(\det P_{12}=\det P_{23}=1\), hence
\(\det P_{13}=1\). If \(\xi\) is the repeated cubic eigenvalue,
the latter determinant is \((-1)^4(1\cdot\omega\cdot\omega^2
\cdot\xi)^2=\xi^2\). Thus \(\xi=1\), and the eigenspaces of
weights twelve and twenty are simple.

Let \(C,D'\) be the two braid generators on \(X^3\) obtained from
\(-iR_X\). We return to the multiplicity notation of
Proposition~\ref{prop:cubic-six}, dividing each weighted multiplicity
by \(\sqrt3\). These new
multiplicities are integers because the squared dimensions of
simples in \(X^3\) lie in the square class of three. The resulting
spectral dimensions are \(64,48,80\). The partial traces of the
rescaled crossing and its inverse are \(-i\id_X\) and \(i\id_X\),
so the traces of \(CD'\) and \(C(D')^{-1}\) after division are
\(-4\) and \(4\). Substitution in the character table gives
\[
 \begin{aligned}
 (\ell_0,\ell_1,\ell_2)&=(h,h-6,h+10),\\
 (m_0,m_1,m_2)&=(30-2h,40-2h,24-2h),\qquad w=3h,
 \end{aligned}
\]
where \(6\le h\le12\). On the two simple eigenspaces
\(V_{12},V_{20}\), the calculation in~\eqref{eq:negative-characters}
gives, with \(\xi_{12}=\theta_X^4\omega^{-2}\) and
\(\xi_{20}=\theta_X^4\omega^{-4}\),
\[
 \begin{aligned}
  \chi_X(V_{12})&=\xi_{12}\frac{48-2(m_0+m_2)}4
                  =\xi_{12}(2h-15),\\
  \chi_X(V_{20})&=\xi_{20}\frac{80-2(m_0+m_1)}4
                  =\xi_{20}(2h-15).
 \end{aligned}
\]
Indeed, the change of normalization multiplies the full twist
by \((-i)^6=-1\), which cancels the sign in
\((i\omega^j)^{-2}=-\omega^{-2j}\). The denominator is
\(d_X/\sqrt3=4\).
For \(d=12,20\) the character
\(\chi_{V_d}(X)=4\sqrt3\,\chi_X(V_d)/d\) is integral over
\(\ZZ\). After removing the root of unity and squaring, we find
that \((2h-15)^2/3\) and \(3(2h-15)^2/25\) are integers.
Hence \(3\mid h\) and \(5\mid h\), contradicting \(6\le h\le12\).
\end{proof}

\section{Structure and spectra for square-free squared dimensions}
\label{sec:squarefree-structure}

When \(d_X^2\) is square-free, the simple object \(X\) remains
simple under de-equivariantization. If \(\gen X\) is weakly
group-theoretical, its adjoint subcategory has a pointed core.
We use the multiplication
on \(XX^*\) to identify the action on this core, then recover the
eigenvalues of the self-braiding from the ribbon trace. The argument
places no bound on the number of prime divisors of \(d_X^2\).

\begin{theorem}\label{thm:squarefree-structure}
Let \(X\) be a simple object of a braided fusion category such that
\(\E=\gen X\) is weakly group-theoretical and \(n=d_X^2\) is a square-free
positive integer. Write \(n=2^\delta m\), with \(m\) odd and
\(\delta\in\{0,1\}\). Set \(\D=\E_{\ad}\) and \(A=XX^*\). Then \(\E\) is
solvable.

Write \(C_j\) for the cyclic group of order \(j\) and put
\[
 L=C_n=L_2\oplus\bigoplus_{p\mid m}L_p,
 \qquad L_2=C_{2^\delta},\qquad L_p=C_p\quad(p\mid m),
\]
where \(p\) ranges over odd primes. There are a bicharacter \(\beta\)
on \(L\) and a group
\[
 \gen{-\id_L}\ \leq\ G\ \leq\prod_{p\mid m}\{\pm1\}
\]
acting on the odd prime components by signs and fixing \(L_2\), with
the following properties.
\begin{enumerate}
\item There is a braided equivalence \(\D\simeq(\Vect_L^\beta)^G\).
Here \(\Vect_L^\beta\) is the category of \(L\)-graded vector spaces
with trivial associator on the simple labels and braiding given by
\(\beta\). The action permutes the labels with the standard tensor
structure. The restriction of \(\beta\) to each prime component of
order greater than one is nontrivial. As a tensor category,
\(\D\simeq\Rep(\widehat L\rtimes G)\), and \(\FPdim(\D)=n|G|\).
\item The algebra \(A\) corresponds to the graded group algebra
\(\CC[L]\) with \(G\) permuting its standard basis. Thus \(A\) is
multiplicity-free, with one self-dual simple \(Y_O\) of dimension \(|O|\)
for each \(G\)-orbit \(O\) in \(L\). In particular, \(G[X]=\{\one\}\)
if \(n\) is odd, and \(G[X]=\{\one,f\}\) for a fermion \(f\) if \(n\) is even.
\item The square \(X^2\) has an invertible summand \(b\) and satisfies
\(X^2\cong bA\). In particular, \(X^2\) is multiplicity-free.
\end{enumerate}
The empty product of sign groups is trivial, so the statement includes
\(n=1,2\).
\end{theorem}

\begin{proof}
Choose a maximal Tannakian subcategory \(\mathcal T=\Rep(G)\) of
\(\D\) and consider \(F:\E\to\E_G\) as in Section~\ref{sec:descent}.
The group \(G\) is at first arbitrary. By the description of simple
equivariant objects~\cite[Corollary~2.13]{BN},
\(F(X)\) is the sum of \(s\) distinct simples with common multiplicity
\(r\) and common dimension \(\sqrt n/(rs)\). Its constituents have
squared dimension \(n/(rs)^2\), a rational algebraic integer. Since
\(n\) is square-free, \(r=s=1\) and \(Z=F(X)\) is simple.

Let \(t\in G\) be the degree of \(Z\) in the braided \(G\)-crossed
category \(\E_G\). The object \(F(A)=ZZ^*\) is neutral, so
\(A\in\mathcal T'\) by~\cite[Proposition~4.56(i)]{DGNO}.
Since \(\D=\gen A\), the subcategory \(\mathcal T\) is central in
\(\D\). Thus the core \(\B\) is all of \(\D_G\), and the restriction
\(F|_{\D}:\D\to\B\) is braided and dominant. The category \(\D\) is
integral by Lemma~\ref{lem:adjoint} and weakly group-theoretical
by subcategory closure. Natale's core theorem~\cite[Theorem~1.1]{NatCore} now shows that \(\B\) is pointed.

\emph{The algebra and the action.}
Write \(L\) additively for the group of simple labels of \(\B\).
For any \(a\in L\) and a representative \(P_a\) we have
\[
 \Hom(P_a,ZZ^*)\simeq\Hom(P_aZ,Z).
\]
The latter space has dimension one if \(P_aZ\cong Z\) and zero
otherwise. These stabilizing labels form a subgroup of \(L\).
Since \(ZZ^*\) generates \(\B\) by dominance, this subgroup is all
of \(L\). Consequently \(F(A)=\bigoplus_{a\in L}P_a\) and \(|L|=n\).
The group is abelian by the braiding and cyclic by square-freeness.

The multiplication on \(F(A)\) determines both the tensor structure
and the \(G\)-action in these coordinates. Indeed, \(F\) takes the
endomorphism algebra \(A\) to the endomorphism algebra \(ZZ^*\) with
its \(G\)-equivariant structure. Choose the \(P_a\) as the simple
summands of this algebra, with \(P_0=\one\) included by the unit.
Each restricted multiplication
\[
  m_{a,b}:P_a\otimes P_b\longrightarrow P_{a+b}
\]
is an isomorphism. Indeed, under the displayed adjunction its
composite with inclusion into \(ZZ^*\) corresponds to
\(P_aP_bZ\to P_aZ\to Z\), a composite of isomorphisms. The functor
from \(L\)-graded vector spaces sending the label \(a\) to \(P_a\),
extended by direct sums, is a tensor equivalence with tensorators
\(m_{a,b}\). Its coherence and unit axioms are precisely associativity
and unitality of the algebra. In these coordinates the hexagons
express that the braiding is given by a bicharacter \(\beta\).

Let \(T_g\) denote the action functor and \(u_g:T_g(F(A))\to F(A)\)
the equivariant algebra isomorphism. It restricts to
\(u_{g,a}:T_g(P_a)\to P_{ga}\). With \(J_g\) denoting the tensorator
of \(T_g\), the algebra condition gives
\[
 u_{g,a+b}\, T_g(m_{a,b})\,J_g(P_a,P_b)
   =m_{ga,gb}(u_{g,a}\otimes u_{g,b}).
\]
The equivariance condition similarly restricts to
\(u_{g,ha}\,T_g(u_{h,a})=u_{gh,a}\,\gamma_{g,h}(P_a)\), with
\(\gamma_{g,h}:T_gT_h\to T_{gh}\) the action coherence map.
These maps, extended by the identity on multiplicity spaces, are
natural on all graded vector spaces since morphisms preserve the
grading. They exhibit the equivalence as \(G\)-equivariant for the
ordinary permutation action on labels. The algebra in these
coordinates is exactly \(\CC[L]\) with this permutation action.

The kernel of the action on \(L\) acts trivially on \(\CC[L]\), hence
on every object in the fusion subcategory it generates. This is
all of \(\D\), including the copy of \(\Rep(G)\) supported at label
zero. The regular representation forces the
kernel to be trivial. Finally, an \(L\)-grading is the weight-space
decomposition for an action of \(\widehat L\). Equivariance for \(G\)
amounts to the semidirect product relation for the dual action.
This gives \(\D\simeq\Rep(\widehat L\rtimes G)\) as tensor categories
and \(\FPdim(\D)=n|G|\).

\emph{The sign action.}
The bicharacter is \(G\)-invariant because the action is braided.
Different prime components pair trivially by coprimality of their
orders. Suppose the restriction to a component \(L_p\) of order \(p\)
were trivial, allowing also \(p=2\) when \(\delta=1\). The subgroup
\(L_p\) is characteristic, so \(\Vect_{L_p}\) would be a \(G\)-stable
Tannakian subcategory of \(\B\). By~\cite[Corollary~4.31(iii)]{DGNO}
its equivariantization would be a Tannakian subcategory of \(\D\)
strictly containing \(\mathcal T\). Hence for a generator \(e_p\) of
\(L_p\) the value \(\beta(e_p,e_p)\) has order \(p\). If \(ge_p=v e_p\),
invariance gives \(v^2=1\) in \(\mathbb F_p\). Thus \(G\) acts by signs
on the odd prime components and fixes \(L_2\). Faithfulness identifies
\(G\) with a subgroup of the product of the sign groups.
In particular \(\widehat L\rtimes G\) is solvable, so \(\D\) is
solvable by~\cite[Proposition~4.5(ii)]{ENO}. Solvability of \(\E\)
follows from Lemma~\ref{lem:solvable-braided-joins}.

For each orbit \(O\) let \(Y_O\subset A\) be the sum of the homogeneous
lines indexed by \(O\). A graded \(G\)-stable subspace of \(Y_O\) is
the sum of lines in a union of orbits, so \(Y_O\) is simple. These
simples are pairwise nonisomorphic and exhaust \(A\).

We next show that \(t\) acts by simultaneous inversion. For \(a\in O\),
let \(G_a\) be its stabilizer and put
\(G_a^\perp=\{\chi\in\widehat G:\chi|_{G_a}=1\}\).
The tensor product \(\chi Y_O\) is isomorphic to \(Y_O\) exactly when
\(\chi\in G_a^\perp\). Indeed, an isomorphism on the line at \(a\)
must intertwine the \(G_a\)-actions, and any such isomorphism extends
by translation to all lines in the orbit. The objects \(\chi X\),
\(\chi\in\widehat G\), are pairwise nonisomorphic, since the
component of \(A\) at \(0\in L\) is the trivial \(G\)-representation.
Reciprocity gives
\[
 \pair{\chi X}{Y_O X}=\pair{\chi^{-1}Y_O}A
 =\begin{cases}
 1 & \text{if }\chi\in G_a^\perp,\\
 0 & \text{otherwise}.
 \end{cases}
\]
Since \(|G_a^\perp|=|O|=d_{Y_O}\), comparison of dimensions gives
\[
 Y_O X\cong\bigoplus_{\chi\in G_a^\perp}\chi X.
\]

Suppose \(ta=a\). Each character in this sum centralizes \(X\), since
its monodromy with \(X\) is the scalar \(\chi(t)=1\) by the crossed
braiding formula in the proof of~\cite[Proposition~4.56]{DGNO}.
As \(\theta_\chi=1\), every summand of \(Y_O X\) has twist \(\theta_X\).
Balancing now makes the monodromy of \(Y_O\) and \(X\) scalar.
By~\cite[Proposition~3.22]{DGNO}, \(Y_O\) centralizes \(XX^*\) and
hence \(\D\). Applying the dominant braided functor \(F|_{\D}\), we see
that \(a\) lies in the radical of the pairing
\((a,b)\mapsto\beta(a,b)\beta(b,a)\). On each odd prime component
this pairing is nondegenerate, since \(\beta(e_p,e_p)^2\) still has
order \(p\). Thus \(t\) fixes no nonzero element of any odd prime
component. Its sign there must be \(-1\), proving \(t=-\id_L\).

The orbits are therefore closed under negation. Dualizing the
permutation basis identifies \(Y_O^*\) with \(Y_{-O}=Y_O\). The singleton
orbits are exactly the labels of \(L_2\). For even \(n\), the nonzero
label of \(L_2\) gives an invertible \(f\) of order two with self-braiding
\(-1\), hence twist \(-1\) in the positive ribbon structure. The assertion
about \(G[X]\) follows from~\eqref{eq:stabilizer-decomposition}.

\emph{An invertible in the tensor square.}
Since \(t^2=1\), the object \(Z^2\) lies in the neutral component of
\(\E_G\). Using the braiding in \(\E\) before applying \(F\) gives
\[
  Z^2(Z^2)^*\cong F(A^2)\cong n\bigoplus_{a\in L}P_a.
\]
For each simple \(W\subset Z^2\), the object \(WW^*\) is therefore a
sum of invertibles in \(L\). By reciprocity these form a subgroup
and each occurs once. Thus \(d_W^2\) divides \(n\). Also, \(d_W\) is
an integer by Lemma~\ref{lem:integer} applied to \(Z^2\). Since \(n\)
is square-free, \(d_W=1\).

The group \(L\) preserves the support of \(Z^2\) under left tensor
product because \(P_aZ\cong Z\). The action is free since each \(W\)
is invertible. As \(d_{Z^2}=n=|L|\), there is just one orbit and
all multiplicities are one.

To find an invertible summand of \(X^2\), we need a \(G\)-fixed point
of this \(L\)-torsor. The actions are compatible because
\(T_g(P_aW)\cong P_{ga}T_g(W)\). After choosing an origin on the
quotient torsor by \(L_2\), the action of \(t\) has the form
\(x\mapsto c-x\) because \(t\) acts on \(L/L_2\) by inversion.
Its unique fixed point solves \(2x=c\) in the odd-order group \(L/L_2\).
Since \(G\) is abelian, the point is \(G\)-fixed. For odd \(n\) this is
already a fixed point on the original torsor.

For even \(n\) the two lifts are \(W\) and \(F(f)W\). Their self-braiding
scalars are opposite. In fact, \(fX\cong X\) and \(\theta_f=-1\) imply
that \(f\) has monodromy \(-1\) with \(X\), hence trivial monodromy with
\(X^2\). Both \(f\) and \(X^2\) lie in \(\mathcal T'\) because their images
are neutral. On this centralizer \(F\) is braided, so \(F(f)\) centralizes
\(W\) and has self-braiding \(-1\). The hexagon identities thus give
\(c_{F(f)W,F(f)W}=-c_{W,W}\) as scalars on the corresponding simple
tensor squares. The \(G\)-action on the neutral component preserves
the braiding, so it fixes both lifts.

In either case the fixed summand inherits the equivariant structure
of \(Z^2\) by multiplicity one. Its lift \(b\) is an invertible summand
of \(X^2\), and Lemma~\ref{lem:invertible-square} gives \(X^2\cong bA\).
\end{proof}

\begin{corollary}\label{cor:squarefree-two-primes}
In Theorem~\ref{thm:squarefree-structure}, if \(m=pq\) is a product
of two distinct odd primes, the only possibilities for \(G\) are the
simultaneous inversion group \(C_2\) and the full sign group
\(C_2\times C_2\). In the first case \(\FPdim(\D)=2n\) and in the
second \(\FPdim(\D)=4n\). The noninvertible constituents of \(A\)
have dimension two in the first case. In the second they have
dimension two on labels supported on one odd prime component and
dimension four on labels supported on both.
\end{corollary}

\begin{proof}
These are the two subgroups of the sign group containing simultaneous
inversion. The dimensions follow by counting orbits.
\end{proof}

Balancing determines the square of each eigenvalue on the summands
of \(X^2\). The trace fixes the remaining signs up to the choice on
the component of order two.

\begin{theorem}[Square-free Gaussian spectrum]
\label{thm:squarefree-spectrum}
Under the hypotheses of Theorem~\ref{thm:squarefree-structure}, write
\(L_{\mathrm{odd}}=\bigoplus_{p\mid m}L_p\). For \(x\in L_{\mathrm{odd}}\)
let \(q(x)\) be the unique odd-order square root of \(\beta(x,x)\).
For some sign \(\eta\in\{\pm1\}\), the normalized self-braiding
\(R_X=\theta_X^{-1}c_{X,X}\) has weighted spectrum
\[
 \left\{\lambda\,q(x)(\eta i)^e:
   x\in L_{\mathrm{odd}},\quad 0\le e\le\delta\right\},
 \qquad
 \lambda=\frac{\sqrt n}
 {(1+\delta\eta i)\sum_{x\in L_{\mathrm{odd}}}q(x)}.
\]
Here \(e\) is integral and \(\lambda\) is a root of unity. Each label contributes weight one,
so the value indexed by \((x,e)\) has total weight
\(2^{|\{p:x_p\ne0\}|}\). There are
\(2^\delta\prod_{p\mid m}\frac{p+1}{2}\) distinct values, and
\(c_{X,X}\) has projective order \(4^\delta m\).
\end{theorem}

\begin{proof}
Identify \(L\) with \(L_{\mathrm{odd}}\oplus L_2\), writing \(e\) for the
second coordinate. Under the equivalence of
Theorem~\ref{thm:squarefree-structure}, the twist of the simple
\(Y_O\) for the orbit of \((x,e)\) is
\(\beta(x,x)(-1)^e\). Indeed, the standard positive pivotal structure
on graded vector spaces is invariant under permutations of labels,
so it induces the positive structure on the equivariantization.
The twist is the self-braiding scalar on each invertible grade.
Since \(X^2=bA\) and \(b\) centralizes \(\D\) by
Lemma~\ref{lem:pointed-centralizes}, balancing gives
\[
 R_X^2|_{bY_O}=\theta_b\theta_X^{-4}\beta(x,x)(-1)^e.
\]
Choose a root of unity \(\alpha\) with
\(\alpha^2=\theta_b\theta_X^{-4}\). By multiplicity-freeness, \(R_X\)
acts on \(bY_O\) by a scalar \(\alpha s_{x,e}q(x)i^e\), with signs
\(s_{x,e}\in\{\pm1\}\) constant on each orbit. Since the dimensions
are the orbit sizes, Lemma~\ref{lem:spectral} yields
\[
 S:=\sum_{x,e}s_{x,e}q(x)i^e=\alpha^{-1}\sqrt n.
\]
In coordinates on \(L_p\), each factor of \(q(x)\) has the form
\(\zeta_p^{u_px_p^2}\) with \(u_p\in\mathbb F_p^\times\). Counting
the square roots of each residue gives
\(\sum_{z\in\mathbb F_p}\zeta_p^{u_pz^2}=\chi_p(u_p)\tau_p\).
By~\eqref{new:eq:gauss-square}, the unsigned sum
\[
 S_0=(1+\delta i)\prod_{p\mid m}
         \sum_{z\in\mathbb F_p}\zeta_p^{u_pz^2}
\]
is \(\sqrt n\) times a root of unity. Thus \(\rho=S/S_0\) is a
root of unity and \(S-S_0\) is divisible by \(2\) in the ring of
algebraic integers.

Choose a valuation \(v\) above \(2\) normalized by \(v(2)=1\) in a
number field containing these quantities. Since \(v(S_0)=\delta/2\),
we have \(v(\rho-1)\ge1-\delta/2\). A root of unity congruent to \(1\)
at this prime has order a power of two, since an odd-order
root \(u\ne1\) of order \(d\) cannot satisfy both \(u\equiv1\)
and \(1+u+\cdots+u^{d-1}=0\) modulo the prime. For a primitive
\(2^j\)-th root \(u\), \(j\ge1\), and odd positive \(k\), the ratio
\((1-u^k)/(1-u)\) reduces to \(k\) and is a unit at this prime.
The product of \(1-u^k\) over the odd residues is \(\Phi_{2^j}(1)=2\),
so \(v(1-u)=2^{1-j}\). It follows that
\(\rho\in\{1,-1\}\) if \(\delta=0\), and
\(\rho\in\{1,-1,i,-i\}\) otherwise.

The distinct values \(q(x)\) are linearly independent over \(\QQ(i)\).
For each odd prime \(p\), the exponents \(u_p x_p^2\) form a proper
subset of \(\mathbb F_p\). The only rational relation among all \(p\)
powers of \(\zeta_p\), up to scaling, is their sum. Hence the indicated
subset of powers is independent. Products of these independent sets
remain independent over \(\QQ(i)\) by the cyclotomic degree formula
for the pairwise coprime conductors \(4\) and \(p\mid m\).

For a value \(y\) of \(q\), let \(h=|q^{-1}(y)|\). Comparing coefficients
of \(y\) in \(S=\rho S_0\) gives
\[
 \sum_{q(x)=y}\sum_{e=0}^{\delta}s_{x,e}i^e
   =h\rho(1+\delta i).
\]
The real part on the right is \(\pm h\). If \(\delta=1\), the imaginary
part is also \(\pm h\). Each sum of \(h\) signs on the left must attain
the corresponding extreme, with the same sign for every fiber.
Thus \(s_{x,e}=s_e\) is independent of \(x\). Taking \(\lambda=\alpha s_0\)
and, in the even case, \(\eta=s_1/s_0\), the trace identity gives
the stated formula for \(\lambda\).

The fibers of \(q\) consist of the independent choices of signs of
the nonzero \(x_p\), giving the weights and the count. Ratios to the
value at \((0,0)\) have orders dividing \(4^\delta m\), and these
ratios include a primitive \(p\)-th root for every \(p\mid m\) and a
primitive fourth root if \(\delta=1\). This proves the order claim.
\end{proof}

\section{Generating collections and property F}\label{sec:consequences}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Corollary~\ref{new:cor:prime-solvability} and
Theorems~\ref{thm:two-odd-primes}, \ref{thm:four-eight},
\ref{thm:triple-large} and~\ref{thm:triple-three} cover the
three infinite families in~\eqref{eq:range}. The integers in
\([1,48]\) outside these families are
\[
 1,2,4,8,9,16,18,25,27,32,36,45,48.
\]
Theorem~\ref{thm:small-interval} covers the first seven. The last six
follow, in order, from Theorems~\ref{thm:twentyfive},
\ref{thm:twentyseven}, \ref{thm:thirtytwo}, \ref{thm:six},
\ref{thm:45} and~\ref{thm:fortyeight}. For every square-free value,
solvability follows from Theorem~\ref{thm:squarefree-structure}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:global}]
The subcategories generated by the individual simples are weakly
group-theoretical by Theorem~\ref{thm:main}. The category is their join and is
therefore weakly group-theoretical by
Lemma~\ref{lem:join}. If the squared dimensions are square-free,
each subcategory is solvable, and their join is solvable by
Lemma~\ref{lem:solvable-braided-joins}.
In any weakly integral category the squared dimensions of
simple objects are integers~\cite[Proposition~3.5.7]{EGNO}.
Thus generators of dimension strictly less than seven have squared
dimension in \(\{1,\ldots,48\}\).

By~\cite[Theorem~7.2]{GN}, the braid group homomorphism
\[
 B_n\longrightarrow\Aut_{\C}(V^{\otimes n}),\qquad
 \sigma_i\longmapsto
 \id_V^{\otimes(i-1)}\otimes c_{V,V}\otimes\id_V^{\otimes(n-i-1)}
\]
has finite image for every \(V\) and every \(n\ge2\), using the
usual associativity identifications. Equivalently, all the induced
linear representations on \(\Hom_{\C}(S,V^{\otimes n})\) have
finite image. For fixed \(n,V\), the direct sum over simple \(S\)
is finite and faithful on the endomorphism algebra.
\end{proof}

\begin{corollary}\label{cor:converse}
Let \(\C\) be a braided fusion category generated by simple
objects of dimension strictly less than seven. Suppose \(\C\) has a pivotal structure
whose left dimensions are positive on every nonzero object
in \(\mathcal Z_2(\C)\cap\C_{\ad}\). Then
\[
 \C\text{ has property~F}\quad\Longleftrightarrow\quad
 \FPdim(\C)\in\ZZ.
\]
This includes pseudounitary braided fusion categories and
nondegenerate pivotal braided fusion categories.
\end{corollary}
\begin{proof}
Property~F implies weak integrality by Li and Ruan~\cite[Theorem~1.1]{LR}.
For the nondegenerate pivotal case see also~\cite[Theorem~1.1]{ABCPT}.
The converse follows from Corollary~\ref{cor:global}. The positivity hypothesis follows from
the positive spherical structure in the pseudounitary case and from
triviality of the center in the nondegenerate pivotal case.
\end{proof}

\begin{remark}
For a simple object \(X\) with \(d_X<7\) in a pseudounitary
braided fusion category, finiteness of the braid images of \(X\) alone
is equivalent to \(d_X^2\in\ZZ\). The forward implication is~\cite[Corollary~1.2]{LR}, and the converse follows by applying
Theorem~\ref{thm:main} and~\cite[Theorem~7.2]{GN} to \(\gen X\).
\end{remark}

\paragraph{The first value outside the range.}
The least positive integer outside \(\mathcal M\) is \(49\).
Suppose \(d_X=7\) and \(\gen X\) is not weakly group-theoretical.
Theorem~\ref{lem:descent} forces \(k=1\), since \(k=7\)
would leave a generator of dimension one. Since \(b\) is a proper divisor of \(49\), we have \(b=1\) or \(7\).
If \(b=7\), then~\eqref{eq:obstruction} would require a noninvertible simple of
dimension six in the core, contrary to Theorem~\ref{thm:six}
and Lemma~\ref{lem:core-pointed}. Hence \(b=1\). The nonunit
dimensions of \(XX^*\) must partition \(48\) into members of
\(\mathcal P\setminus\{6\}\), so \(XX^*\) has at most five simple
summands counted with multiplicity. If \(X^2\) has no invertible
summand, every constituent has dimension at least seven by
Theorem~\ref{thm:complement} and the results for integral dimensions
through six. These restrictions alone do not settle the case \(d_X=7\).

\end{document}